\documentclass[11pt,a4paper,twoside]{article}
\usepackage[margin=26mm,top=27mm,bottom=31mm,headheight=15pt,headsep=6mm,footskip=19pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,mathrsfs,booktabs,array,enumitem}
\usepackage{microtype,xcolor,titlesec,fancyhdr}
\definecolor{ink}{HTML}{183653}
\definecolor{bodyink}{HTML}{172432}
\definecolor{teal}{HTML}{006B61}
\definecolor{linecol}{HTML}{96BBC5}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdfauthor={Adam Henriksson},pdftitle={Counterexamples to a conjecture of Einsiedler and Lindenstrauss — Zero entropy in higher-rank diagonal actions},bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Oc}{\mathcal O}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\diag}{diag}
\newtheoremstyle{result}{8pt}{7pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.4em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\titleformat{\section}{\Large\color{ink}\sffamily\bfseries}{\thesection.}{.6em}{}
\titleformat{\subsection}{\large\color{ink}\sffamily\bfseries}{\thesubsection.}{.6em}{}
\titleformat{\paragraph}[runin]{\normalfont\color{ink}\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{3.4ex plus .6ex minus .4ex}{1.4ex}
\titlespacing*{\subsection}{0pt}{2.4ex plus .4ex minus .2ex}{1.2ex}
\titlespacing*{\paragraph}{0pt}{1.1ex}{.45em}
\setlist{itemsep=2pt,topsep=5pt,parsep=0pt,leftmargin=1.8em}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 3pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 3pt minus 3pt}
\color{bodyink}\thispagestyle{first}
\vspace*{1pt}
\begin{center}
{\fontsize{15.6}{19}\selectfont\sffamily\bfseries\color{ink}Counterexamples to a conjecture of Einsiedler and Lindenstrauss\par}
\vspace{3pt}
{\fontsize{12.7}{15}\selectfont\sffamily\color{ink}Zero entropy in higher-rank diagonal actions\par}
\vspace{9pt}
{\large Adam Henriksson\par}
{\small\sffamily\color{teal}Revised December 28, 2026\par}
\end{center}
\vspace{2pt}
\noindent\textbf{\color{ink}Abstract.}
We give zero-entropy counterexamples to Conjecture 2.4 of Einsiedler and Lindenstrauss in its unrestricted split-torus formulation. For each $r\ge 2$ we construct a diagonal action of $\Z^r$ on an $S$-arithmetic quotient of $\SL_{2r+2}$. Its first generator can realize any ergodic binary process with nonatomic future. Every lower-rank algebraic factor is constant, even after restriction to a subgroup of finite index. The measures have compact support and are singular to every almost homogeneous probability. We can choose the process so that every element has entropy zero. In a real example on a lattice quotient of $\SL_8(\R)$ the largest measure of an orbit of a proper closed subgroup is $1/2$. For Theorem~\ref{result:2} and Lemma~\ref{result:3} we present a computer-assisted proof, verified in Lean. The results have not been independently reviewed.

\section{Introduction}\label{sec:1}

Suppose two commuting diagonal matrices $a$ and $b$ generate a discrete copy of $\Z^2$ and preserve
an ergodic probability measure. If $b$ acts trivially on a factor, the induced action there is
generated by $a$ alone. Can one account in this way for every nonhomogeneous ergodic measure?

Einsiedler and Lindenstrauss \cite[Conjecture 2.4]{r3} ask more generally whether such a measure
must have a nonconstant algebraic factor on which the acting group has no two independent
elements. They consider closed subgroups of products of maximal local split tori. Their
formulation adapts the main conjecture of Katok and Spatzier \cite{r6} and Conjecture 2 of Margulis
\cite{r10}. The examples of Rees, discussed in \cite[\S2.1.2]{r3} and \cite[\S9]{r2}, have such a rank-one factor.

In our examples one can see a rank-one factor quite explicitly. For instance, in Theorem~\ref{result:2}
with $r=2$ we can choose the measure so that the values of a fixed smooth function at successive
iterates of $a$ form a sequence of independent fair coin tosses. The matrix $b$ leaves the entire
sequence unchanged. The same function and the same two matrices work for a coding of an
irrational rotation, in which case every element has entropy zero. In either case every lower-rank
map obtained from a homomorphism as below is constant on the support.

\paragraph{The factor convention.}
We use left actions on right cosets, passing from $\Gamma\backslash G$ to $G/\Gamma$ by
inversion. Two elements of an abelian group are independent in the sense of \cite{r3} if they generate
a discrete copy of $\Z^2$. Suppose $A_0$ is the acting group, $L\le G$ is closed, $A_0\le L$ and $x\in G/\Gamma$.
Put $L_x=\{l\in L:lx=x\}$. We consider the maps
\[
  lx\longmapsto\phi(l)B\in P/B,\qquad
  \phi:L\longrightarrow P,\qquad
  \phi(L_x)\subset B,
  \tag{1}\label{eq:1}
\]
where $\phi$ is a continuous homomorphism, $P$ is a locally compact second countable group and
$B$ is a closed subgroup. For an action of rank $r$ the map has lower rank if $\phi(A_0)$ contains no
discrete copy of $\Z^r$. We test the rank in $P$ before passing to the cosets of $B$. In rank two this
is the condition in \cite[Conjecture 2.4, alternative 2]{r3}. For $r>2$ it allows more maps, since the
conjecture always excludes two independent elements in $\phi(A_0)$.

There are two points about the wording of \cite[Conjecture 2.4]{r3}. We read \emph{algebraic homeomorphism}
as homomorphism. The condition on the image of $\Gamma$ also needs a choice of base point,
since $\Gamma$ need not be contained in $L$. For $x=g\Gamma$ the stabilizer is $L\cap g\Gamma g^{-1}$. The condition
in (\ref{eq:1}) is then necessary and sufficient for the map to be well defined. Allowing all continuous
homomorphisms gives a larger class of maps than the algebraic ones.

A probability is homogeneous if it is invariant under a closed subgroup which acts transitively
on an orbit of full measure. Following Lindenstrauss \cite[Definition 1.3]{r8}, we call a probability
\emph{almost homogeneous} if it has the form
\[
  \int_{J/(J\cap\operatorname{Stab}_G(m_0))} j_*m_0\,d\lambda(j),
  \tag{2}\label{eq:2}
\]
where $m_0$ is homogeneous, $J\le G$ is closed and $\lambda$ is invariant probability on the indicated
quotient. Taking $J$ trivial gives the homogeneous probabilities.

\subsection{The role of the compact group}\label{sec:1.1}

The rank-two case of Theorem~\ref{result:2} takes place in $\SL_6(\R\times\Q_3)$. The real diagonal entries determine
both integer parameters. At the finite place there is also a factor $4^n$ in the group of $3$-adic
units. Its powers rotate the direction in which a digit is written. As the direction varies, a
subgroup whose orbit has positive measure must contain a whole block of elementary matrices.
Repeating this for the other blocks gives the entire finite-place group. This is what prevents a
homomorphism in (\ref{eq:1}) from retaining the first sequence.

The distinction between homogeneous and almost homogeneous measures matters here. Einsiedler
and Lindenstrauss \cite[\S3.1]{r4} constructed a joining by averaging over a compact group of
twists. In Section~\ref{sec:6.3} we explain how a specialization of their example already gives a negative
answer to the unrestricted question. Such a joining is itself an average of the form (\ref{eq:2}). The
measures in Theorem~\ref{result:2} are singular to every such average.

Over $\R$ a single involution can play the role of the compact group. The resulting measure in
Theorem~\ref{result:4} gives mass at most $1/2$ to each orbit of a proper closed subgroup, and the bound
is attained. Passing to the identity component restores a rank-one factor. With continuous
rotations one can make the bound zero and the acting group connected (Theorem~\ref{result:6}), but the
group is then no longer split over $\R$. Section~\ref{sec:4} explains why these examples leave the intrinsic
class-A question and the full positive diagonal case open.

In Sections~5--7 we put the binary process in the center of a two-step unipotent group. This
allows a mixing action in the remaining noncompact coordinates. In Section~\ref{sec:8} we use a single
smooth function to transfer joint moments at distinct times. We also obtain arbitrarily slow
decay of correlations at zero entropy, using the alternative choice of auxiliary processes in
Section~\ref{sec:2.6}.

\subsection{Detecting singularity on a quotient}\label{sec:1.2}

We use $G=\SL_N(\R)$ or $\SL_N(\R)\times\SL_N(\Q_3)$, with any discrete $\Gamma$. The argument applies also
to closed subgroups of these groups with their own discrete subgroups.

\begin{lemma}\label{result:1}
Suppose $\mu$ is the law of $g\Gamma$ for a random representative $g$, and $p$ is real analytic on
an open set of real matrices containing $g_\infty$ almost surely. If $p(g_\infty)$ has a nonatomic law carried
by a Lebesgue-null Borel set $\mathcal C$, then $\mu$ is mutually singular with every probability (\ref{eq:2}) and with
any countable mixture of them.
\end{lemma}

\begin{proof}
For Borel $E\subset\R$, let $X_E$ consist of cosets with some representative whose real part is
in the domain of $p$ and whose $p$-value belongs to $E$. On each member of a countable open
cover of the quotient, choose a continuous local section. Every other lift is obtained by right
multiplication by some $\gamma\in\Gamma$. Thus $X_E$ is Borel, since $\Gamma$ is countable. For each countable $D$,
$\mu(X_{\mathcal C\setminus D})=1$.

Write $\nu$ as in (\ref{eq:2}), with $m_0$ homogeneous on $J_0g_0\Gamma/\Gamma$. Its null sets are those of the image of the
product Haar measure class on $J\times J_0$ under $(j,j_0)\mapsto jj_0g_0\Gamma$. Indeed on a transitive quotient
with invariant probability, averaging that probability over a Haar-equivalent probability on the
group gives it back. The pushforwards from individual starting points all have the same null
sets by right quasi-invariance. Apply this observation successively on the two quotients.

For each of $J$ and $J_0$ in the two-place case, take its intersection with $\SL_N(\R)\times\SL_N(\Z_3)$.
This open subgroup has countable index and its real projection is proper with compact kernel.
The image is a closed Lie subgroup and the projected Haar measure is Haar. Thus countably
many translated smooth measure classes on real analytic charts suffice. In the real case the
closed subgroup theorem gives this directly.

For each $\gamma\in\Gamma$, cover the domain of $p((jj_0g_0\gamma)_\infty)$ by countably many connected analytic
coordinate neighborhoods on the real chart pairs. On a nonconstant chart a partial derivative
that is not identically zero vanishes only on a null set. Submersion coordinates on the regular
part show that the preimage of $\mathcal C$ is null. Put the constant chart values into $D$ over all charts
and all $\gamma$. Then $D$ is countable and $\nu(X_{\mathcal C\setminus D})=0$, whereas $\mu(X_{\mathcal C\setminus D})=1$. For a countable
mixture we take the union of the corresponding sets $D$.
\end{proof}

\section{Zero entropy at every rank}\label{sec:2}

We use the two completions of $\Q$ at $\infty$ and at $3$. Put $\Oc=\Z[1/3]$, $K=\R\times\Q_3$, and $X_N=
\SL_N(K)/\SL_N(\Oc)$ with diagonal embedding of the ring. Write $\Omega=\{0,1\}^{\Z}$ and $(T\varepsilon)_i=\varepsilon_{i+1}$. A
binary process is a $T$-invariant probability $\eta$. We call its future nonatomic if the law of $(\varepsilon_i)_{i\ge0}$
has no atoms. The past then has no atoms either. To see this, suppose some arbitrarily long
words starting at zero have probability at least $\delta>0$. By passing successively to subsequences
we may keep each initial segment fixed. The resulting infinite word has probability at least $\delta$, a
contradiction. By stationarity the same bound on word probabilities holds for words ending at
$-1$. We use natural logarithms for entropy. Smooth functions on these quotients are smooth
in the real variables and locally constant in the finite variables in product charts.

\begin{theorem}\label{result:2}
Let $r\ge2$ and $N=2r+2$. One can choose a closed diagonal group $A=
\{a(\mathbf n):\mathbf n\in\Z^r\}\simeq\Z^r$ in $\SL_N(K)$, a compact invariant set $\mathcal K\subset X_N$ and a smooth compactly
supported real function $F$ with the following properties. For every ergodic binary process $\eta$
with nonatomic future there is an $A$-ergodic invariant probability $\mu$ on $\mathcal K$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.85em]
\item There is a continuous factor on $\mathcal K$ with law $\eta$ and action $T^{n_1}$. Its digit at zero is $F$, and
\[
  h_\mu(a(\mathbf n))=|n_1|h_\eta(T).
\]
\item For every finite-index $A_0\le A$ and every closed $L\ge A_0$, if $\mu(Lx)>0$ then $\mathcal K\subset Lx$. On
any such orbit every map (\ref{eq:1}) for which $\phi(A_0)$ contains no discrete $\Z^r$ is constant on $\mathcal K$.
\item For every proper $\Q$-algebraic subgroup $\mathbf M<\SL_N$ and every $g,h\in\SL_N(K)$,
\[
  \mu(g\mathbf M(K)h\Gamma/\Gamma)=0,\qquad\Gamma=\SL_N(\Oc).
\]
The measure is mutually singular with every almost homogeneous probability.
\end{enumerate}
The orbit, factor obstruction and singularity assertions persist on ergodic components after
finite-index restriction. For a suitable choice of $\eta$ one can take $\mu$ with pure point spectrum,
zero entropy for every element, and support on which the action is minimal and uniquely
ergodic.
\end{theorem}

\subsection{A cycle of two-dimensional blocks}\label{sec:2.1}

Let $s=r+1$. On a direct sum of $s$ coordinate planes put
\[
  p_i=(1,1)^{\mathsf T}\text{ in plane }i,\qquad
  f_i=(1,-1)\text{ on plane }i,\qquad
  X_i=p_i f_{i+1}.
\]
We read the subscripts modulo $s$. For $j\ne i+1$ the product $X_iX_j$ is zero by the positions of
the blocks, and for $j=i+1$ it is zero since $(1,-1)(1,1)^{\mathsf T}=0$. Thus $U(z)=I+\sum_i z_iX_i$ is an
additive unipotent group, denoted by $U$ as well.

\begin{lemma}\label{result:3}
Over either local field, elementary one-parameter subgroups on the edges of a
strongly connected directed graph on the coordinate indices generate the special linear group.
This applies in particular to the full blocks $(i,i+1)$.
\end{lemma}

\begin{proof}
Along a simple path the identity $[I+xE_{ij},I+yE_{jk}]=I+xyE_{ik}$ for distinct indices
supplies the direct edge inductively. This gives every elementary subgroup, hence the whole
group by row reduction. The cycle of full blocks allows a path between any two coordinates,
including those in the same block.
\end{proof}

Choose a linear map $w:\Z^r\to\Z^s$ with coordinate sum zero. With $e_i$ the domain basis, $b_i$
the range basis and $B_*=(s-2)(s-1)/2$, take
\[
\begin{aligned}
 w(e_1)&=(1,0,2,3,\ldots,s-2,-B_*),\\
 w(e_2)&=(1,1,2,3,\ldots,s-2,-B_*-1),\\
 w(e_j)&=b_j-b_s\qquad (3\le j\le r).
\end{aligned}
\]
The intervening list runs over the integers $j$ with $2\le j\le s-2$, so is empty for $s=3$. The
first two coordinates show independence of the first two columns modulo the others, so $w$ has
full rank. Set $\ell_i=w_i-w_{i+1}$. Then $\ell_1(\mathbf n)=n_1$, every $\ell_i(e_1)$ is nonzero and $\ell_i(e_2)\ne0$ for $i>1$.
In rank two this gives
\[
  w(m,n)=(m+n,n,-m-2n),\qquad
  \ell=(m,m+3n,-2m-3n).
\]
At both places let $d(\mathbf n)$ act on plane $i$ by $3^{w_i(\mathbf n)}I_2$. It belongs to $\Gamma$. Let $C=\overline{4^{\Z}}\subset\Z_3^\times$ and let
$k(u)$ be the identity at infinity and $\diag(u^i,u^{-i})$ on plane $i$ at $3$. Define
\[
  a(\mathbf n)=d(\mathbf n)k(4^{n_2}).
\]
The real projection is proper and injective on $\Z^r$, since $w$ is injective over $\R$. The group is
closed and discrete.

\subsection{Coding and the invariant law}\label{sec:2.2}

Define
\[
  z_\infty(\varepsilon)=\sum_{j\ge0}\varepsilon_j3^{-j-1},\qquad
  z_3(\varepsilon)=-\sum_{j<0}\varepsilon_j3^{-j-1},\qquad
  z=(z_\infty,z_3).
\]
Then $3z(\varepsilon)=z(T\varepsilon)+(\varepsilon_0,\varepsilon_0)$. In the real series the sum of all possible differences after the
first differing digit is at most half the contribution of that digit. In the $3$-adic series the first
differing digit, read from $-1$ backwards, determines the valuation of the difference. Thus the
two series determine the future and the past, respectively.

The same is true of $z$ modulo $\Oc$. Indeed, if the difference of two codes belongs to $\Oc$, its finite
coordinate is in $\Z_3$, so the difference is a diagonal integer. Its real coordinate lies in $[-1/2,1/2]$
and hence vanishes. We shall also use that the range of $z_\infty$ has Lebesgue measure zero. Fixing
the first $j$ digits covers it by $2^j$ intervals of length $3^{-j}/2$. Define
\[
  \Phi:C\times\Omega^s\longrightarrow X_N,\qquad
  (u,\varepsilon^1,\ldots,\varepsilon^s)\longmapsto k(u)U\big((z(\varepsilon^i))_{i=1}^s\big)\Gamma.
\]
This is a continuous embedding. Indeed equality of images puts $U(-z')k(u/u')U(z)$ in $\Gamma$, where
$z,z'$ now denote the tuples. Its real part lies in $U$, which is defined by rational linear equations
on entries. The finite part lies in $U$ as well. Hence $k(u/u')_3$ belongs to $U(\Q_3)$, forcing $u=u'$.
The differences of corresponding codes belong to $\Oc$, proving injectivity. Compactness gives the
embedding. Let $\mathcal K$ be its image. The compact sets given by the two values of $\varepsilon^1_0$ are disjoint,
so real bump functions and compact open indicators in product charts give a single smooth
compactly supported $F$ reading this digit.

Conjugation by $d$ scales $X_i$ by $3^{\ell_i}$ and $U(\Oc)\le\Gamma$. Thus in these coordinates the action is
\[
  (u,(\varepsilon^i)_i)\longmapsto(4^{n_2}u,(T^{\ell_i(\mathbf n)}\varepsilon^i)_i).
  \tag{3}\label{eq:3}
\]
Let $m_C$ be Haar probability on $C$. On the first sequence take the prescribed law $\eta$. On each
of the others use the coding of an irrational rotation, with the initial points independent of
one another and of the other coordinates. For angle $\theta_i$ the coding of a uniform $x\in\R/\Z$
has bits $\mathbf 1_{[0,1/2)}(x+j\theta_i)$. Choose $1,\theta_2,\ldots,\theta_s$ rationally independent. Distinct intercepts are
distinguished by a forward iterate and by a backward iterate, since the two translates of the
interval differ on an open set. In particular both half-laws are nonatomic. Writing $\eta_i$ for the
coding laws, we take
\[
  \mu=\Phi_*(m_C\times\eta\times\eta_2\times\cdots\times\eta_s).
\]

The element $a(e_2)$ fixes the first sequence and is ergodic on the remaining product. Indeed
every continuous character of $C$ has finite image, since $C$ is profinite, and every nontrivial one
is nontrivial at $4$. Rational independence and $\ell_i(e_2)\ne0$ for $i>1$ then exclude a nontrivial
invariant character of the product rotation. An invariant set therefore depends, up to a null
set, only on the first sequence. On this sequence $a(e_1)$ acts by $T$, so ergodicity of $\eta$ proves
ergodicity of $\mu$.

Projection onto the first sequence gives the asserted continuous factor. Its entropy in direction
$\mathbf n$ is $h_\eta(T^{n_1})=|n_1|h_\eta(T)$. The other coordinates are factors of a compact group rotation,
which has entropy zero. The product formula for entropy now gives (i) by (\ref{eq:3}). We use here
the usual entropy identities for products, powers and factors, as in \cite[Chapter 4]{r11}.

\subsection{Forcing the entire finite-place group}\label{sec:2.3}

Let $A_0\le A$ have finite index. Choose an integer $b>0$ with $a(b\Z^r)\subset A_0$. Suppose $\mu(Lx)>0$
and $x=g\Gamma$. By countability of $\Gamma$ there is some $\gamma\in\Gamma$ for which a positive set of representatives
$k(u)U(z)$ belongs to $Lg\gamma$. All these sets are measurable, since the locally compact groups in
question are second countable and their orbits are countable unions of compact sets.

Fix an edge $i$. By Fubini there is a set of $u$ of positive Haar measure with the following
property. For each such $u$ we can fix the sequences other than the $i$th so that a set of positive
$\eta_i$-measure remains, where $\eta_1=\eta$. Taking left differences of two representatives in that section
gives elements of $L$ on the additive plane
\[
  (x,y)\longmapsto\big(I+xX_i,\ I+y\operatorname{Ad}(k(u)_3)X_i\big).
\]
Let $H$ be the inverse image of $L$ under this homomorphism, and put $H_0=H\cap(\R\times\Z_3)$.
Fixing one of the two sequences and varying the other shows that both projections of $H_0$ are
uncountable, by nonatomicity of the two half-laws. Its real projection is closed since $\Z_3$ is
compact. The only uncountable closed subgroup of $\R$ is $\R$ itself. Thus for each $x\in\R$ we can
choose $y_j\in\Z_3$ with $(3^{-j}x,y_j)\in H_0$. Multiplying by $3^j$ and taking the limit gives $(x,0)\in H_0$.

Subtracting the real part from an element with nonzero finite part gives $(0,y)\in H$ with
$y\ne0$. Its integer multiples are dense in $\{0\}\times y\Z_3$. Conjugation by $a(be_1)$ multiplies this finite
parameter by $3^{b\ell_i(e_1)}$ without a twist. Since $\ell_i(e_1)\ne0$, its positive and negative powers give
the whole finite line.

For $j=i+1$ cyclically, the four coefficients of $\operatorname{Ad}(k(u)_3)X_i$ in block $(i,j)$ are signed monomials
with exponents
\[
  i-j,\quad i+j,\quad -i-j,\quad -i+j.
\]
They are distinct for distinct positive $i,j$. A nonzero Laurent polynomial cannot vanish on
infinitely many $u$. Thus these lines span the whole block. The entries in a single off-diagonal
block multiply to zero, so their unipotents add. By Lemma~\ref{result:3},
\[
  D_0=U(\R)\times\SL_N(\Q_3)\ \le L.
  \tag{4}\label{eq:4}
\]
Every representative $k(u)U(z)$ used to define $\mathcal K$ lies in $D_0$. At least one of their cosets lies in
$Lx$. Hence $Lx=L\Gamma/\Gamma$ and $\mathcal K\subset Lx$.

Choose $l_0\in L$ with $l_0x=\Gamma$. With base point $\Gamma$ the target stabilizer becomes $\phi(l_0)B\phi(l_0)^{-1}$.
Renaming it $B$, we have $\phi(L\cap\Gamma)\subset B$. If $\phi(A_0)$ contains no discrete $\Z^r$, there is an escaping
sequence $a(\mathbf n_j)\in A_0$ with images tending to the identity. Take multiples of a kernel element or,
for an injective image, use nondiscreteness. The spread of the entries of $w(\mathbf n_j)$ tends to infinity
by full rank and zero sum. Pass to fixed maximum and minimum indices. At $3$ the root with
row in the maximum plane and column in the minimum plane is contracted, since the extra
factors are units. For such a root element $v$,
\[
  \phi(v)=\lim_j\phi(a(\mathbf n_j)va(\mathbf n_j)^{-1})=1.
\]
The kernel is normal in $L$. Conjugating this root group by signed permutation matrices of
determinant one gives all the elementary groups of $\SL_N(\Q_3)$, so $\phi$ is trivial on the entire finite
factor. Since $U(\Oc)\subset D_0\cap\Gamma$ and $\Oc$ is dense in $\R$, closedness gives $\phi(U(\R))\subset B$. This proves
(ii).

\subsection{Algebraic translates and singularity}\label{sec:2.4}

For (iii) repeat the section argument on $g\mathbf M(K)h\gamma$. Left differences now lie in $g\mathbf M(K)g^{-1}$.
At $3$ a positive section supplies infinitely many distinct parameters on each indicated line for
infinitely many $u$. The defining polynomial equations vanish identically on each such line.
The same spanning and generation argument gives $g_3\mathbf M(\Q_3)g_3^{-1}=\SL_N(\Q_3)$, impossible for a
proper algebraic subgroup. Indeed each elementary line is Zariski dense in its algebraic root
group and these groups generate $\SL_N$. No invariance of the translate was used.

For singularity apply Lemma~\ref{result:1} to the real entry $(1,3)$, which is exactly $z_\infty(\varepsilon^1)$. For an index-$k$
restriction every invariant set of positive mass has mass at least $1/k$, since its translates cover
almost all the space by ergodicity. The component probabilities are thus normalized restrictions
to finitely many atoms of the invariant sigma algebra. Absolute continuity gives (ii) and (iii)
on each component, also for further finite-index restrictions.

\subsection{A minimal example}\label{sec:2.5}

Take $\eta$ to be a rotation coding as well, choosing $\theta_1$ so that $1,\theta_1,\ldots,\theta_s$ are linearly independent
over $\Q$. For each sequence let $S_i$ be the closure of the coded circle. There is a continuous
intercept map $S_i\to\R/\Z$. Indeed close the graph of the coding in the compact product. A
limiting sequence prescribes all digits away from boundary visits. Distinct intercepts differ at
an iterate strictly inside the separating open set, so the projection of the closed graph to $S_i$ is
a continuous bijection. The reverse projection is one-to-one off the countably many boundary
intercepts. Every nonempty cylinder in $S_i$ has positive measure, since a finite word attained
at a boundary persists for small positive changes of intercept by the half-open convention.

On $C\times\prod_i S_i$ the intercept maps give a factor onto a compact group rotation. Its acting
subgroup is dense by the character argument for $e_2$ followed by $e_1$, so Haar probability is the
unique invariant law there. The fibres are singletons outside a Haar-null set. Thus every invariant
probability projects to Haar probability and is determined by this projection. Moreover the
intercept map is a measure-theoretic isomorphism. The characters of the compact group pull
back to joint eigenfunctions whose linear span is dense in $L^2$. The cylinder argument shows
that the law has full support on $C\times\prod_i S_i$. Every nonempty closed invariant subset carries
an invariant probability by averaging over integer boxes, proving minimality. This completes
Theorem~\ref{result:2}.

For this minimal example the description persists topologically under finite-index restriction.
The closure of the restricted translations has finite index in $C\times\mathbb T^s$, hence is open and contains
$\{1\}\times\mathbb T^s$. The preimages of its cosets are clopen in the support. On each coset the restricted
translations are dense, so every invariant probability on the corresponding piece projects to
normalized Haar measure on that coset. Almost every fibre is a singleton, which proves uniqueness.
The normalized restriction of our measure has full support on the piece since the piece is
relatively open. The same averaging argument now gives minimality.

\paragraph{Finite covers.}
For $\Gamma'\le\Gamma$ of index $k$, consider $G/\Gamma'\to G/\Gamma$ with $G=\SL_N(K)$. The preimage
of $D_0\Gamma/\Gamma$ is a union of at most $k$ orbits of $D_0$. On a positive-mass supporting orbit upstairs
for a lift whose projection is absolutely continuous with respect to $\mu$, projection and (\ref{eq:4}) give
$D_0\le L$. A lower-rank map is constant on each of the $D_0$-orbits that it meets. Indeed the
kernel calculation still applies, and the stabilizer at each lattice representative contains $U(k!\Oc)$
by the permutation action on the sheets. These parameters are dense at infinity. Restriction
to $a(k!\Z^r)\cap A_0$ preserves each of these orbits, since $d(k!\Z^r)$ normalizes $D_0$ and acts trivially on
the sheets above $\Gamma$. Thus for an $A_0$-invariant lift the maps are constant almost everywhere on
almost every restricted ergodic component giving the indicated orbit positive mass. The same
analytic witness works upstairs, testing all representatives downstairs.

\subsection{Mixing on the components of the first generator}\label{sec:2.6}

The rotation codings in Section~\ref{sec:2.2} make it easy to compute the entropy. For the application
to correlations we shall need a different choice. The generator $a(e_1)$ fixes $u$. If the prescribed
process is mixing, we would like $a(e_1)$ to be mixing for each fixed $u$, without changing the
entropy formula, the set $\mathcal K$ or the function $F$.

It suffices to take independent nonconstant mixing binary processes of zero entropy for the
other sequences. Indeed, each $\ell_i(e_1)$ is nonzero, so at fixed $u$ the first generator is a product of
nonzero powers of mixing shifts. Also $\ell_i(e_2)\ne0$ for $i>1$. The product on these coordinates is
mixing and hence its product with the ergodic rotation on $C$ is ergodic. The proof of Theorem~\ref{result:2}
now applies, since the argument with sections only uses independence and nonatomicity of the
two halves.

Here is one source of such processes. On a compact quotient of $\SL_2(\R)$ take the time-one
horocycle map with Haar probability, and record visits to a measurable set of measure strictly
between zero and one. For the lattice we can take the inverse image in $\SL_2(\R)$ of a cocompact
surface group in $\operatorname{PSL}_2(\R)$. Mixing follows, for instance, from the Howe--Moore theorem \cite{r5}. We
give the short argument for this case.

Write $u(t)=I+tE_{12}$ and let $U$ denote the unitary representation by left translation. Suppose
$|t_j|\to\infty$ and $U_{u(t_j)}f$ has a weak limit. For fixed $s$ choose $g_j=\diag(c_j,c_j^{-1})$ with $c_j^2=1+s/t_j$
and $c_j>0$ for large $j$. Then $g_j\to 1$ and
\[
  g_j u(t_j)=u(s)u(t_j)g_j.
\]
Taking inner products with a fixed vector and using strong continuity, we see that the weak limit
is fixed by $u(s)$. A vector fixed by every $u(s)$ is fixed by $\SL_2(\R)$, by the two-dimensional shear
identity in the proof of Lemma~\ref{result:11} and contraction of the opposite root. Thus for mean-zero $f$
every weakly convergent subsequence has limit zero, proving mixing.

In a right-invariant metric the norm of the derivative of the $j$th iterate is $O((1+j)^2)$ by
the adjoint formula. A cover by balls of radius proportional to $\epsilon/(1+n)^2$ therefore spans the
first $n$ iterates at scale $\epsilon$. By compactness and finite dimension only polynomially many balls
are needed. Both topological and measure entropy are zero. An atom of the one-sided process
would return to itself by recurrence, and hence be periodic. By ergodicity the law would be
supported on a periodic orbit. This is impossible for a mixing process in which both digits
have positive probability. The same argument applies to the past.

Taking such a process on the first sequence as well gives mixing for each fixed $u$ and zero
entropy for every element of $A$.

\section{A real diagonal action with a sharp orbit bound}\label{sec:3}

Over $\R$ we can replace the $3$-adic rotation of Section~\ref{sec:2} by a single involution. The resulting
measure is the average of two probabilities, each carried by an orbit of a proper closed subgroup.
We show that no such orbit can have positive mass for both probabilities. The obstruction to
lower-rank factors depends on having an element that interchanges the two branches, as we
shall see in Section~\ref{sec:4}.

\begin{theorem}\label{result:4}
There are a lattice $\Gamma$ conjugate to $\SL_8(\Z)$ in $G=\SL_8(\R)$, a closed diagonal
subgroup $A\simeq\R^2\times(\Z/2\Z)$ and an $A$-invariant ergodic probability $\mu$ on $G/\Gamma$ with compact
support and pure point spectrum. Every element of $A$ has entropy zero. For every proper
closed subgroup $L<G$ and every $x\in G/\Gamma$,
\[
  \mu(Lx)\le 1/2. \tag{5}\label{eq:5}
\]
Equality occurs. The measure is mutually singular with every almost homogeneous probability.
If $L$ is closed, $L\ge A$ and $\mu(Lx)>0$, then $L=G$ and every lower-rank map (\ref{eq:1}) on $Lx$
is constant. These last two conclusions also hold with $A$ replaced by a suitable torsion-free
discrete subgroup $A'\simeq\Z^2$ of $A$ for which $\mu$ is ergodic.
\end{theorem}

\subsection{Quadratic units and three sequences}\label{sec:3.1}

Let $E=\Q(\sqrt{2})$ and $R=\Z[\sqrt{2}]$. Write $c^+$ and $c^-$ for the images of $c\in E$ under the embeddings
taking $\sqrt{2}$ to $\sqrt{2}$ and $-\sqrt{2}$, respectively, and $\bar c$ for its conjugate. Consider the Minkowski lattice
\[
  \Lambda=\{(a^+,b^+,a^-,b^-):a,b\in R^2\}\subset\R^8
\]
with the four coordinate planes in the displayed order. Put $\Gamma=\operatorname{Stab}_G(\Lambda)$. A positively
oriented basis matrix of $\Lambda$, rescaled to determinant one, conjugates $\SL_8(\Z)$ to $\Gamma$. Thus one can
equally well use the standard lattice and conjugate the real split torus.

Put $q=3+2\sqrt{2}$, so $\bar q=q^{-1}$. Let
\[
  D(t,s)=\diag(q^t I_2,q^s I_2,q^{-t} I_2,q^{-s} I_2), \qquad
  k=\diag(1,-1,1,-1,1,-1,1,-1).
\]
Both $D(\Z^2)$ and $k$ preserve $\Lambda$. Write $D=D(\R^2)$ and $A=D\langle k\rangle$. With the columns $p_i$ and
rows $f_j$ of Section~\ref{sec:2}, put $X_{ij}=p_i f_j$. We use the three ordered pairs of edges
\[
  (12,34), \qquad (23,41), \qquad (13,31).
\]
Here $ij$ denotes the block in row $i$ and column $j$. For three pairs of real numbers $z$, indexed in
this order, put $U(z)=I+\sum z_{ij}X_{ij}$, summing over the six edges. Since all products of two of
the $X_{ij}$ vanish, the matrices $U(z)$ form a six-dimensional additive group $U$.

If the $i$th pair is $(c_i^+,c_i^-)$ with $c_i\in R$ for $i=1,2,3$, then $U(z)\in\Gamma$. Indeed the terms added
by the three pairs to the coordinates $a,b$ of the lattice are, respectively,
\[
  b\mapsto c_1Pb\text{ in }a,\qquad
  a\mapsto c_2P\bar a\text{ in }b,\qquad
  a\mapsto c_3P\bar a\text{ in }a,\qquad
  P=\begin{pmatrix}1&-1\\1&-1\end{pmatrix}.
\]
The inverse subtracts the same terms. Conjugation by $D(t,s)$ multiplies the entries of pair $i$
by $q^{\ell_i(t,s)}$ and $q^{-\ell_i(t,s)}$, where
\[
  (\ell_1,\ell_2,\ell_3)=(t-s,t+s,2t).
\]

To a binary sequence $\varepsilon$ we assign the pair $z(\varepsilon)=(z^+(\varepsilon),z^-(\varepsilon))$ given by
\[
  z^+(\varepsilon)=\sum_{j\ge0}\varepsilon_j q^{-j-1},\qquad
  z^-(\varepsilon)=-\sum_{j\ge1}\varepsilon_{-j}q^{1-j}.
\]
Then $(qz^+,q^{-1}z^-)=z(T\varepsilon)+(\varepsilon_0,\varepsilon_0)$. Since $q>2$, the first differing digit in either series
determines the sign of the difference. The range of $z^+$ is null, since fixing the first $j$ digits
covers it by $2^j$ intervals of length $q^{-j}/(q-1)$. For two codes the absolute product of the
coordinate differences is at most $q/(q-1)^2=1/4$. If the difference belongs to the Minkowski
lattice of $R$, the product is the norm of an algebraic integer and hence an integer. It follows
that the difference is zero.

Take three independent circle codings $\varepsilon^i$ as in Section~\ref{sec:2}, with $1,\theta_1,\theta_2,\theta_3$ linearly independent
over $\Q$. Write $z$ for the tuple of the three pairs $z(\varepsilon^i)$. Independently of the codes and of one
another, choose $(t,s)$ uniformly in $[0,1)^2$ and $\delta$ uniformly in $\{0,1\}$. Let $\mu$ be the law of
\[
  D(t,s)k^\delta U(z)\Gamma. \tag{6}\label{eq:6}
\]
Allowing the closed square, both signs and all binary sequences gives a compact set of representatives.
We call the part of the construction with sign $\delta$ fixed a branch and write $\mu_\delta$ for its
law. Thus $\mu=(\mu_0+\mu_1)/2$.

\subsection{Invariance, spectrum and ergodicity}\label{sec:3.2}

Left translation by $D(v)$ adds $v$ to $(t,s)$. To return to the unit square we subtract the integer
part $(m,n)$ of $(t,s)+v$. By the conjugation and lattice formulas above, this replaces
$\varepsilon^i$ by $T^{\ell_i(m,n)}\varepsilon^i$. These shifts preserve the joint law by stationarity and independence, and $k$
interchanges the signs. Thus $\mu$ is invariant. Only the integral translations need preserve the
lattice.

Write $\mathbb T=\R/\Z$ and let $x_i$ be the three uniform circle intercepts. For each sign we use
coordinates on $\mathbb T^5$ given by
\[
  (t,s,\ x_1+\theta_1\ell_1(t,s),\ x_2+\theta_2\ell_2(t,s),\ x_3+\theta_3\ell_3(t,s))\pmod{1}.
\]
These coordinates have Haar law. Choosing $(t,s)$ in the half-open square recovers the original
parameters modulo null sets. In these coordinates $D(v)$ translates by $(v,(\theta_i\ell_i(v))_i)$, since the
shifts of the intercepts cancel the change from subtracting $(m,n)$. A character $h\in\Z^5$ trivial
on all these translations satisfies
\[
  h_1+h_3\theta_1+h_4\theta_2+2h_5\theta_3=0,\qquad
  h_2-h_3\theta_1+h_4\theta_2=0.
\]
Rational independence gives $h=0$. Hence $D$ acts ergodically at each sign, and $A$ acts ergodically
on the whole parameter space. The characters of $\mathbb T^5\times(\Z/2\Z)$ give an eigenbasis, and
every translation has entropy zero. Pure point spectrum and zero entropy pass to the factor
(\ref{eq:6}).

For each nonzero character $h$ of $\mathbb T^5$ the corresponding linear functional of $v$ is nonzero. We
can therefore choose $v$ outside the countably many lines on which one of these functionals
belongs to $\frac12\Z$. The same character test shows that $D(v)k$ is ergodic on the product of the
torus and the sign group. For any $w$ linearly independent of $v$, the subgroup $A'$ generated by
$D(v)k$ and $D(w)$ is discrete and isomorphic to $\Z^2$. The factor is ergodic for $A'$ as well.

\newpage
\subsection{The mass of a proper orbit}\label{sec:3.3}

Since $k\in\Gamma$, we may represent (\ref{eq:6}) by $D(t,s)U_\delta(z)$, where $U_\delta(z)=k^\delta U(z)k^{-\delta}$. Write $U_\delta$ for
the corresponding group. Suppose $\mu_\delta(Lg\Gamma/\Gamma)>0$. As $\Gamma$ is countable, for some $\gamma\in\Gamma$ the
representatives belong to $Lg\gamma$ on a set of parameters of positive measure. By Fubini we can
fix the three sequences so that the remaining set of $(t,s)$ has positive planar measure. For
representatives $g_1,g_2$ in this section with parameters $v_1,v_2$, we have $g_1g_2^{-1}=D(v_1-v_2)\in L$.
By Steinhaus's theorem $L$ contains a neighborhood of the identity in $D$, hence all of $D$.

We may now remove the factors $D(t,s)$ on the left. For each of the three pairs, fix the
other two sequences so that the section in the remaining sequence has positive measure. The
intersection of $L$ with the corresponding two-dimensional subgroup of $U_\delta$ is a closed additive
subgroup of the plane. It contains the differences of the codes in this section, so both coordinate
projections are uncountable by nonatomicity of the two halves. Conjugation by $D$ preserves
the subgroup and acts on it by all $\diag(q^a,q^{-a})$, $a\in\R$.

Such a subgroup is the whole plane. Indeed it contains a vector $(x,y)$ with $xy\ne0$, by
addition if necessary. The tangents to the curve $a\mapsto(q^a x,q^{-a}y)$ at two distinct parameters
are linearly independent. By the closed subgroup theorem they belong to the Lie algebra of the
subgroup, which therefore has dimension two. This proves $U_\delta\le L$. One of the representatives
in $Lg\gamma$ now belongs to $L$, so the orbit contains the identity coset and the whole branch.

If the orbit has positive mass for both signs, then $L$ contains $U_0$ and $U_1$. In the basis
$v_\pm=(1,\pm1)^{\mathsf T}$ on every plane, $U_0$ contains the elementary line with row $(i,+)$ and column
$(j,-)$ on each indicated edge $ij$, and $U_1$ contains the line with the signs reversed. The graph
on the four planes contains the directed cycle $12,23,34,41$ and the odd cycle $13,34,41$. Between
any two vertices we can choose a path through vertex $1$ and change its parity by inserting the
odd cycle there. Each step reverses the sign, so the graph on the eight signed indices is strongly
connected. Lemma~\ref{result:3} gives $L=G$.

This proves (\ref{eq:5}). The subgroup $U_0D$ is proper, since its diagonal blocks are scalar. It is closed
as well. If a sequence of its elements converges in $G$, the reciprocal diagonal blocks bound both
$t$ and $s$. Passing to a convergent subsequence of these parameters leaves a convergent sequence
in the closed group $U_0$. The orbit of the identity coset under $U_0D$ carries the whole branch
with $\delta=0$, so equality holds in (\ref{eq:5}).

For $L$ containing $A$ or $A'$, each $L$-orbit is invariant under the corresponding ergodic action.
Positive mass therefore implies full mass and hence $L=G$. For a lower-rank map (\ref{eq:1}), apply
the argument of Section~\ref{sec:2} to $A'\simeq\Z^2$. Along a sequence escaping to infinity in $A'$ with images
tending to the identity, the difference between the largest and smallest real exponents tends
to infinity. Passing to a subsequence fixes the indices of these exponents. The elementary
subgroup with row at the minimum and column at the maximum contracts, so it lies in the
kernel of $\phi$. By normality the kernel contains every elementary subgroup. Thus $\phi$ is trivial.

Finally, on the open set $g_{11}\ne0$ the function $p(g)=g_{13}/g_{11}$ takes the value $z^+(\varepsilon^1)$ on the
representatives in (\ref{eq:6}). Its law is nonatomic and carried by the null set found above. Lemma~\ref{result:1}
proves singularity for $\mu$ and for each $\mu_\delta$. This proves Theorem~\ref{result:4}.

\subsection{Arbitrarily small sharp bounds in higher dimension}\label{sec:3.4}

We can obtain $2^m$ branches of equal mass by using $m$ commuting involutions. We choose the
subspaces in each block so that any two distinct branches suffice for the generation argument.

\begin{corollary}\label{result:5}
For integers $r\ge2$ and $m\ge1$ put $M=2^m$ and $N=2rM$. Let $G=\SL_N(\R)$.
For a suitable conjugate $\Gamma$ of $\SL_N(\Z)$ there is a compactly supported ergodic probability $\mu$ on
$G/\Gamma$ for a diagonal group $\R^r\times(\Z/2\Z)^m$, with pure point spectrum and mutually singular with
every almost homogeneous probability, such that
\[
  \max_{\substack{L<\SL_N(\R)\ \mathrm{proper\ closed}\\x\in G/\Gamma}}\mu(Lx)=M^{-1}.
\]
On every positive-mass orbit of a closed group containing the acting group, all maps (\ref{eq:1}) whose
acting image contains no discrete $\Z^r$ are constant. If $m\le r$, a discrete subgroup isomorphic
to $\Z^r$ also acts ergodically with this property.
\end{corollary}

\begin{proof}
Put $F_{\mathrm{s}}=(\Z/2\Z)^m$. For $a\in F_{\mathrm{s}}$ let $k_a$ be the diagonal matrix on $\R^M$ whose entries are
the values at $a$ of all the sign characters of $F_{\mathrm{s}}$, each taken once. If $a\ne0$, its two eigenspaces
have dimension $d=M/2$. We choose a rational $d$-plane $V$ such that
\[
  V\oplus k_aV=\R^M\quad(a\ne0).
\]
Indeed, for each $a\ne0$ the determinant $\det[B,k_aB]$ is a nonzero polynomial in the entries of
an $M$ by $d$ matrix $B$. To see this, take the columns of $B$ to be a basis of the graph of an
isomorphism between the two eigenspaces. The product of these finitely many polynomials is
nonzero, so there is a rational matrix at which it does not vanish. Its column space has the
required property. Applying $k_b$ to the decomposition for $a+b$ shows that $k_aV$ and $k_bV$ are
complementary whenever $a\ne b$.

Use the Minkowski lattice of $(R^M)^r$, with the $r$ blocks for the first embedding followed by
the $r$ conjugate blocks. Repeat $k_a$ on the $2r$ blocks, giving determinant one, and denote the
resulting matrix by $k_a$ as well. Let $D(t)$ act by $q^{t_i}$ on block $i$ and by $q^{-t_i}$ on block $i+r$ for
$1\le i\le r$. To the directed cycle on $2r$ vertices add the edge $1\to3$ and its antipode $1+r\to3+r$,
with indices modulo $2r$. Pair each edge with its antipode. The first edges of these pairs have
exponent forms
\[
  t_i-t_{i+1}\ (1\le i<r),\qquad t_r+t_1,\qquad
  \begin{cases}
    2t_1 & r=2,\\
    t_1-t_3 & r>2.
  \end{cases}
\]
Every form is nonzero and its partner has the opposite form.

In each edge block take a basis of $\operatorname{Hom}(\R^M/V,V)$ over $\R$, viewing its elements as endomorphisms
killing $V$ with image in $V$. We may take the matrices integral by clearing denominators
in a rational basis. Their pairwise products vanish. Use the same basis on partner edges.
For each basis vector in each pair of edges take a separate rotation code, with all intercepts
independent and all angles rationally independent together with $1$. As in Theorem~\ref{result:4}, adding
these blocks to the identity gives an additive unipotent group $U$. Each carry on a pair of
edges preserves the lattice. It adds to one coordinate the product of an integral matrix and an
element of $R$ times the input coordinate or its conjugate. The inverse subtracts the carries.

Choose $t$ uniformly in $[0,1)^r$ and $a$ uniformly in $F_{\mathrm{s}}$, independently of one another and of the
codes. Take $\mu$ to be the law of $D(t)k_aU(z)\Gamma$. The torus coordinates in the proof of Theorem~\ref{result:4}
apply with one intercept per code. If a character is trivial on all translations, the sum of
an integer linear form and an integer combination of the exponent forms multiplied by their
respective angles vanishes identically. Comparing coefficients, rational independence and the
fact that every form is nonzero force all the coefficients of the character to vanish. This proves
ergodicity and pure point spectrum.

To apply Lemma~\ref{result:1}, divide each row of a representative $D(t)k_aU(z)$ by its diagonal entry.
This recovers $U(z)$. A linear functional on the first edge block extracting one basis coefficient
then gives the corresponding $z^+$. The resulting function is real analytic where all diagonal
entries are nonzero.

If an $L$-orbit has positive mass for one branch, the section and dilation argument of Theorem~\ref{result:4}
puts the continuous diagonal group and every edge space of that branch in $L$. For two
different branches decompose each block into the corresponding complementary $d$-planes. On
every edge the two spaces give the two full off-diagonal $d$ by $d$ blocks in this decomposition.
The directed cycle and the odd cycle of length $2r-1$ again give strong connectivity on the
signed indices. At each step we can choose any internal coordinate, so Lemma~\ref{result:3} gives $L=G$.
Each branch separately is carried by the orbit of the identity coset under the group generated
by its additive part and the continuous diagonal group, since $k_a\in\Gamma$. This group is proper and
closed by the diagonal block argument. The maximum is therefore $M^{-1}$.

Choose $r$ linearly independent translation vectors. As before we can avoid countably many
affine hyperplanes so that translation by twice the first vector is ergodic on the torus. If $m\le r$,
multiply the corresponding generators by signs generating $F_{\mathrm{s}}$. The square of the first generator
acts ergodically on each branch and the signs permute the branches transitively. Finally, for
either acting group, ergodicity and the orbit bound imply that a supporting group has to
be $G$. The contraction argument applies to any full lattice of translation vectors with signs
attached, since the difference between the largest and smallest real exponents diverges along
every escaping sequence. For the full acting group we can take the integral translations. This
proves the assertions on maps.
\end{proof}

\subsection{Connected groups with a compact rotation}\label{sec:3.5}

We now replace the signs by rotations. The acting group is connected and can be diagonalized
over $\C$. A positive section in the rotation parameters will give all the rotations in the supporting
group, so every orbit of a proper closed subgroup has measure zero.

\begin{theorem}\label{result:6}
Let $r\ge2$, $n=4r$, and $F=\R$ or $\C$. In $G=\SL_n(F)$ take a suitable conjugate
$\Gamma$ of $\SL_n(\Z)$ or $\SL_n(\Z[\mathrm i])$, respectively. There is a closed connected group $A_*\simeq\R^r$ of commuting
normal matrices and an invariant probability $\nu$ of compact support $Y$ with the following
properties.
\begin{enumerate}[label=(\roman*)]
\item The action on $Y$ is minimal and uniquely ergodic with pure point spectrum. Every element
has entropy zero. There is a full lattice in $A_*$ each of whose nonidentity elements acts
minimally and uniquely ergodically on $Y$.
\item For every proper closed subgroup $L<G$ and every $x\in G/\Gamma$,
\[
  \nu(Lx)=0.
\]
The measure is mutually singular with every almost homogeneous probability. For $A_*$ or
any full lattice in it, consider a map (\ref{eq:1}) on a positive-mass orbit. If the acting image
contains no discrete $\Z^r$, the map is constant.
\item Every nonidentity element generates an unbounded group and has a nonfixed recurrent
projective point. These actions can be chosen to converge to the positive split action
uniformly on compact sets of parameters.
\end{enumerate}
\end{theorem}

\begin{proof}
Take $M=2$ in Corollary~\ref{result:5}. On the $2r$ planes use the cycle and the two additional
edges, with the single matrix $P$ of Section~\ref{sec:3} on every edge. There are $r+1$ pairs of edges
and as many independent rotation codes, with angles $\theta_j$ and corresponding forms $\ell_j$. Write
$D(v)$ for the positive diagonal matrix with reciprocal blocks, and $D=D(\R^r)$. Denote the
Minkowski lattice in the proof of the corollary by $\Lambda$. Take $\Lambda$ in the real case and $\Lambda+\mathrm i\Lambda$ in the
complex case. A real basis matrix of $\Lambda$ sends the standard Gaussian lattice to the latter. After
scalar normalization this gives the required conjugacy of its stabilizer with $\SL_n(\Z[\mathrm i])$. The real
matrices giving the carries preserve both lattices.

In the real case let $K_*$ be the group $\mathrm{SO}(2)^{2r}$ of independent rotations of the planes. In the
complex case let $K_*$ be the full determinant-one diagonal unitary group. Parametrize $K_*$ by
$k(\omega)$ for $\omega\in\mathbb T^b$, measuring angles in turns, with $b=2r$ or $4r-1$, respectively. In the complex
case the last phase is minus the sum of the others. For a linear map $B:\R^r\to\R^b$ put
\[
  A_*(v)=D(v)k(Bv),\qquad \nu=\operatorname{law}\bigl(D(t)k(\omega)U(z)\Gamma\bigr)
\]
where $t$ is uniform in $[0,1)^r$, $\omega$ has Haar law on $\mathbb T^b$, and these two variables and the coded
tuple $z$ are independent. The matrices $A_*(v)$ are normal and form an abelian group $A_*$. The
scale factors on the paired blocks show that $v\mapsto A_*(v)$ is proper and injective. Since $K_*$
commutes with $D$, the same lattice carries apply when we reduce $t$ to the unit cube. In the
torus coordinates of Theorem~\ref{result:4}, enlarged by $\omega$, the action is translation by
\[
  W(v)=\bigl(v,(\theta_j\ell_j(v))_j,Bv\bigr)\pmod{1}.
\]
We choose $B$ so that no nonzero integer character annihilates $W(\R^r)$. The calculation
in Corollary~\ref{result:5} deals with characters independent of the last $b$ coordinates. Each remaining
character excludes a proper affine subspace of matrices $B$.

For the projective assertion, let $J$ be the identity on the real angle coordinates in the real
case. In the complex case lift the phases to real numbers of sum zero and let $J$ take the phase
difference within each of the $2r$ planes. In either case $J$ maps onto $\R^{2r}$. We require
\[
  \operatorname{rank}(JB)=r,\qquad JB(\R^r)\cap\Q^{2r}=\{0\}.
\]
The rank condition holds outside a proper algebraic set. For each nonzero rational vector $p$ the
condition $\operatorname{rank}[JB,p]<r+1$ also defines a proper algebraic set. The countable union of all
the excluded sets has Lebesgue measure zero. In particular we may take $B$ arbitrarily small,
giving convergence to $D(v)$ uniformly on compact sets of $v$.

For $v\ne0$, some coordinate of $JBv$ is irrational. In the real case any line in the corresponding
plane is recurrent and moves under $A_*(v)$. In the complex case the relative phase is irrational,
so the complex line through the sum of the two coordinate vectors has the same property. The
powers of $A_*(v)$ are unbounded by the reciprocal scale factors.

\paragraph{Topology of the support.}
Let $S_j$ be the closures of the coded circles as in Section~\ref{sec:2}. Form
the compact suspension of $\R^r\times\prod_j S_j\times K_*$ by identifying
\[
  (t+m,(\varepsilon^j)_j,k)\ \sim\ (t,(T^{\ell_j(m)}\varepsilon^j)_j,k),\qquad m\in\Z^r.
\]
The carry formulas give a continuous map from the suspension to $G/\Gamma$ by sending each class to
the coset of its representative $D(t)kU(z)$. The adjusted intercepts, together with $t\bmod 1$ and
the angles of $k$, give a continuous factor onto the torus on which $W$ acts. Almost every fibre
for Haar measure is a singleton. Indeed, take $t$ in the half-open cube and exclude the countably
many boundary intercepts for each code. The suspended probability has full support by the
cylinder argument of Section~\ref{sec:2}. Its image in $G/\Gamma$ thus has support equal to the whole image
$Y$ of the suspension.

The translations are dense, so Haar probability is the unique invariant law on the torus.
Since almost every fibre is a singleton, the suspended probability is the unique invariant law
on the suspension and has pure point spectrum. It has full support, so the action is minimal.
Indeed, averaging over boxes in $\R^r$ would give an invariant probability on any nonempty closed
invariant subset.

Choose a basis $v_1,\ldots,v_r$ of $\R^r$ such that $W(v)$ generates a dense cyclic subgroup of the torus
for every nonzero integer combination $v$ of the basis vectors. For each such combination and
each nonzero character $h$, the condition $h\cdot W(v)\in\Z$, written in lifted coordinates, excludes
only countably many proper affine hyperplanes in the space of bases. The preceding argument
then gives minimality and unique ergodicity for each such element. Both properties pass to the
continuous image $Y$, as one sees by pulling back continuous test functions and using uniform
convergence of their averages. Pure point spectrum and zero entropy for each element follow
from the rotation model.

\paragraph{Zero mass on proper orbits.}
Suppose $\nu(Lg\Gamma/\Gamma)>0$. By countability of $\Gamma$ and Fubini's
theorem we can fix $\gamma\in\Gamma$ and then the codes so that the representatives lie in $Lg\gamma$ for a set of
$(t,\omega)$ of positive measure. Taking left differences cancels $U(z)$. The Steinhaus--Weil theorem
therefore gives a neighborhood of the identity in $DK_*$ contained in $L$. Since $DK_*$ is connected,
$DK_*\le L$. We can now remove both factors on the left. Varying the codes separately and
applying the paired dilations as in Section~\ref{sec:3} gives every line $I+\R X_{ij}$ on the edges, with $X_{ij}$
equal to $P$ in block $(i,j)$ and zero elsewhere.

In a single edge block unipotent multiplication is addition. We claim that the real span
of the $K_*$-conjugates of $X_{ij}$ is the entire block over $F$. Over $\R$ the left and right rotations
independently turn the column and the row to either coordinate axis. Over $\C$ the four entries
have characters $e_a-e_c$, where $e_a,e_c$ denote the coordinate characters for row $a$ in plane $i$ and
column $c$ in plane $j$. They are distinct even up to sign on the determinant-one torus, since a
difference of weights of sum zero cannot be a nonzero multiple of the all-ones vector. Every
entry of $P$ is nonzero. Taking real cosine and sine Fourier coefficients gives both $E_{ac}$ and $\mathrm i E_{ac}$
up to nonzero real factors. These integrals belong to the span by finite dimensionality. The
cycle of full blocks gives $L=G$ by Lemma~\ref{result:3}.

For a map (\ref{eq:1}) as in (ii), take an escaping sequence in a full lattice whose images tend to the
identity, as in Section~\ref{sec:3}. Along a subsequence we can fix a row plane and a column plane for
which the ratio of the two scale factors tends to zero. The compact factors are isometries on
both planes, so an entire elementary block contracts. Normality gives the trivial homomorphism
on $G$.

Finally write $g_{ij}$ for the 2-by-2 blocks of $g$. Consider the real analytic function
\[
  g\longmapsto\operatorname{Re}\bigl((g_{11}^{-1}g_{12})_{11}\bigr)\quad\text{on }\det(g_{11})\ne0.
\]
The factor $g_{11}^{-1}$ cancels both the scale and the rotation on the first plane, so the function reads
the first $z^+$ coordinate. Lemma~\ref{result:1} proves singularity, also in the complex case by viewing $G$ as
a closed real matrix group.
\end{proof}

The complex action lies in a complex split torus. Einsiedler and Lindenstrauss \cite[Conjecture~2.4]{r3}
require a real split torus at the infinite place. Neither action lies in such a torus.

\section{Connected actions and the role of the base point}\label{sec:4}

We first examine what happens to the example in $\SL_8(\R)$ when we pass to the identity component
of the acting group. We then use the same example to discuss the choice of base point
in the formulation of a lower-rank factor.

\subsection{An explicit rank-one factor after removing the signs}\label{sec:4.1}

In the notation of Section~\ref{sec:3} let $L^+=UD$. The probability $\mu_0$ on $L^+\Gamma/\Gamma$ is $D$-invariant and
ergodic. Writing the elements of $L^+$ with the unipotent factor first, put
\[
  \pi\bigl(U(z)D(t,s)\bigr)=\bigl((z_{12},z_{34}),t-s\bigr)\ \in\ \R^2\rtimes\R,
\]
where $v\in\R$ acts by $\diag(q^v,q^{-v})$. The conjugation formula for the first pair of edges shows
that $\pi$ is a homomorphism. We claim that $\pi$ sends $L^+\cap\Gamma$ into
\[
  \{(c^+,c^-):c\in R\}\rtimes\Z.
\]

Let $U(z)D(t,s)\in\Gamma$. Put $(1,1)^{\mathsf T}$ in the $a$ coordinate of the Minkowski lattice and zero in
the $b$ coordinate, and then interchange the two. The added rank-one blocks kill these vectors,
so $(q^t,q^{-t})$ and $(q^s,q^{-s})$ are conjugate pairs of totally positive units. Every such unit is a
power of $q$. Indeed, multiplying by a power of $q$ we may arrange that its first embedding $x$
belongs to $[1,q)$. If $1<x<q$, the trace $x+x^{-1}$ is an even integer strictly between $2$ and $6$, so
$x=2+\sqrt{3}\notin E$. Thus $t,s$ are integers. Remove the integral $D$ factor and apply $U(z)$ to the
first basis vector of the $b$ coordinate. The two images in the $a$ coordinate give the assertion for
$(z_{12},z_{34})$.

The induced map to the quotient by the displayed discrete subgroup has rank-one acting
image. It is already nonconstant on projecting to the circle coordinate $t-s\bmod 1$. In the fibre
over this coordinate it retains the first coded pair, scaled by the action of $t-s$. The other
branch is the $k$-translate of this one and has the conjugated factor. Thus passage to $D=A^\circ$
gives a lower-rank factor on each branch.

The same applies to the subgroup of $A'$ generated by the squares of the two generators
in Theorem~\ref{result:4}. Its image in $\R$ contains no discrete $\Z^2$, and the square of the chosen ergodic
generator is ergodic on each parameter branch by the choice of $v$.

\subsection{Why rotating lines obstruct a class-A construction}\label{sec:4.2}

The projective condition in Lindenstrauss's definition of class A \cite[Definition~1.4]{r8} requires that
every limit point of the iterates of a projective point be fixed by the element. We take limits
along sequences of exponents tending to infinity in absolute value. For a group the condition
is imposed on every nonidentity element.

\begin{proposition}\label{result:7}
Let a second countable group act ergodically by measure-preserving transformations
on a probability space. Suppose it also acts continuously on a finite-dimensional
projective space over a local field and satisfies the projective condition there. Then any measurable
equivariant map into this projective space is almost surely constant. The same holds
for a Grassmannian when the condition holds in the exterior power.
\end{proposition}

\begin{proof}
Push the probability forward to projective space. For each fixed group element, Poincar\'e
recurrence applied to a countable base shows that almost every point is a limit of its own positive
iterates. The projective condition fixes each such point. Intersect the sets of full measure for a
countable dense subgroup. By continuity almost every point is then fixed by the whole group.
The map is invariant almost everywhere and hence constant by ergodicity. For subspaces apply
this argument to the Pl\"ucker embedding.
\end{proof}

In Section~\ref{sec:2} the lines $[\operatorname{Ad}(k(u)_3)X_i]$ give nonconstant equivariant maps. The generator $a(e_2)$
moves each line, but the line returns along the powers $3^j$ since $4^{3^j}\to1$ in $\Q_3$. This remains
true for any nonzero power of the generator. If we omit the twist, the orbit of the identity
coset under $U(K)\rtimes d(\Z^r)$ carries the measure. Projection onto the first edge and its dilation
gives the factor
\[
  (K\rtimes 3^\Z)/(\Oc\rtimes 3^\Z).
\]
Here the multiplicative group acts by scalar multiplication. Indeed the diagonal entries recover
$d$, which belongs to the lattice, and the remaining integral elements of $U$ are exactly $U(\Oc)$.

In the real example the involution interchanges the two projective directions on each edge.
Every even iterate returns to the starting direction, and the generation argument of Section~\ref{sec:3}
uses both directions. In Theorem~\ref{result:6} the recurrent nonfixed lines have infinitely many distinct
iterates. Proposition~\ref{result:7} rules out the use of these equivariant maps for class-A actions. The
general classification question for such actions remains open here.

\newpage
\subsection{The base point in Conjecture 4}\label{sec:4.3}

We refer to the first arXiv version of Lindenstrauss's survey \cite[Conjecture~4, pp.~5--6]{r8}. In
the real case the second alternative asks for a rational subgroup $\mathbf L$, a proper normal rational
subgroup $\mathbf H$ of $\mathbf L$, and a translate $g$ such that, writing $L$ and $H$ for the groups of real points,
\[
  [A:A\cap L]<\infty,\qquad \mu(gL\Gamma/\Gamma)>0,\qquad
  \operatorname{image}(A\cap L\to L/H)\text{ is not of higher rank}.
\]
The first alternative is virtual homogeneity, a finite average as in (\ref{eq:2}). In coordinates based at
$g$ the acting group is $g^{-1}Ag$. Even for a positive split action the choice of group in the two
intersections matters.

\begin{proposition}\label{result:8}
With the intersections in conditions (1) and (3) as printed in that version,
there is a connected real class-A example in $\SL_8(\R)/\SL_8(\Z)$ satisfying neither alternative. The
example admits a rank-one factor in coordinates based at its supporting translate.
\end{proposition}

\begin{proof}
Change to a basis of $\Lambda$ as at the start of Section~\ref{sec:3}, so that $\Gamma=\SL_8(\Z)$. Write $D_{\mathrm{lat}}$ and
$\nu_0$ for the resulting positive group and the law of the branch $\delta=0$. The group is connected
and real split of dimension two, with positive eigenvalues, and the powers of each nonidentity
element are unbounded. The proof of Theorem~\ref{result:4} shows that $\nu_0$ is ergodic and singular to every
almost homogeneous probability.

We can choose $h\in G=\SL_8(\R)$ so that $hD_{\mathrm{lat}}h^{-1}$ lies in no proper $\Q$-algebraic subgroup.
Indeed fix $0\ne X\in\operatorname{Lie}(D_{\mathrm{lat}})$. The linear span of $\operatorname{Ad}(G)X$ is a nonzero ideal, hence all of $\mathfrak{sl}_8(\R)$.
The Lie algebra of a proper rational algebraic subgroup is proper. A nonzero linear functional
vanishing on this Lie algebra therefore gives, on evaluation at $\operatorname{Ad}(h)X$, an analytic function of
$h$ which is not identically zero. Its zero set is null. There are only countably many rational
algebraic subgroups, so these null sets cannot exhaust $G$.

Put $A_h=hD_{\mathrm{lat}}h^{-1}$ and $\nu=h_*\nu_0$. Conjugation preserves the class-A condition. Translation
preserves the family (\ref{eq:2}), since it conjugates the averaging groups. Hence $\nu$ is not virtually
homogeneous. A closed finite-index subgroup of a connected group is the whole group. Condition
(1) as printed would thus give $A_h\subset L$, forcing $\mathbf L=\mathrm{SL}_8$ by the choice of $h$. Every proper
normal algebraic subgroup is then finite and central. The image of $A_h$ still contains a discrete
$\Z^2$, contrary to condition (3).

At the base point $g=h$ the acting group becomes $D_{\mathrm{lat}}$. We describe a rational group
containing $L^+$ in the lattice basis. Its diagonal part acts by multiplication by two independent
norm-one elements $x,y$ of the quadratic algebra $E$. Its additive part consists of the three
$E$-parameters of Section~\ref{sec:3}. In a $\Q$-basis these formulas are rational. The diagonal part acts
on the three parameters by $x/y,xy,x^2$, respectively. Retaining the first parameter and $x/y$
gives a rational homomorphism with proper normal kernel. Its restriction to the positive real
component gives the factor above in logarithmic coordinates. The translated orbit carries $\nu$,
and with $g^{-1}A_hg$ in the intersections the image has the required lower rank.
\end{proof}

The distinction concerns the placement of the conjugation in the quoted formulation. The
example leaves the coordinate-invariant question open, as well as the question for the full
diagonal action on $\mathrm{PGL}_n(\R)/\mathrm{PGL}_n(\Z)$ in \cite[Conjecture~2.1]{r3} and for its positive component.

\subsection{Comparison of the hypotheses}\label{sec:4.4}

\noindent\begingroup
\small
\begin{tabular}{@{}p{.20\linewidth}p{.33\linewidth}p{\dimexpr.47\linewidth-4\tabcolsep\relax}@{}}
\toprule
\textbf{Example} & \textbf{Acting group} & \textbf{Orbits and factors}\\
\midrule
Theorem~\ref{result:2} & Split at $\infty$ and $3$, with a $3$-adic unit &
Proper rational algebraic translates have mass zero. The factor obstruction persists at finite index.\\
\addlinespace[2pt]
Theorem~\ref{result:4} & Real split, with one involution &
The largest mass of an orbit of a proper closed subgroup is $1/2$.\\
\addlinespace[2pt]
Theorem~\ref{result:6} & Connected, with continuous rotations &
Every orbit of a proper closed subgroup has mass zero.\\
\addlinespace[2pt]
Section~\ref{sec:4.1} & Positive split component of the real diagonal group &
Each branch has an explicit rank-one factor.\\
\bottomrule
\end{tabular}
\par\endgroup

\paragraph{Retaining a large positive split subgroup.}
In Theorem~\ref{result:6} suppose we drop the requirement
in (iii) that every nonidentity element have a nonfixed recurrent projective point. We may then
put $Bv=v_r\beta$, choosing the entries of $\beta$ rationally independent together with $1$ and all the
coding angles. If a character annihilates the translations, comparison of the coefficients of $v_r$
forces every coefficient of a compact angle to vanish. The original character calculation applies
to the remaining coordinates. All conclusions of (i) and (ii) persist. The acting group now
contains a positive split $\R^{r-1}$, given by $v_r=0$, of rank at least two when $r\ge3$.

This split subgroup cannot act ergodically. Indeed, conditioning on $\omega$ expresses $\nu$ as an
average of probabilities invariant under the subgroup. If $\nu$ were ergodic, almost all these probabilities
would equal $\nu$ by extremality. For each fixed $\omega$, however, the conditional probability
gives full mass to the orbit of $k(\omega)\Gamma$ under $Dk(\omega)Uk(\omega)^{-1}$. The diagonal block argument shows
that this group is proper and closed, contradicting (ii).

\section{A central coordinate with a mixing auxiliary action}\label{sec:5}

In rank two we can replace the auxiliary shifts of Theorem~\ref{result:2} by a mixing homogeneous action.
We keep the compact rotation and put the binary process in the center of a two-step unipotent
group. In Section~\ref{sec:7} we make the homogeneous space compact. This will allow us to read a
digit by a single smooth function for all the processes.

We use new notation for the groups and generators in this construction. Put
\[
  \Oc=\Z[1/3],\quad K=\R\times\Q_3,\quad G=\SL_8(K),\quad
  \Gamma=\SL_8(\Oc),\quad X=G/\Gamma.
\]

\begin{theorem}\label{result:9}
There is a closed diagonal subgroup $A=\{a(m,n):(m,n)\in\Z^2\}$ of $G$, isomorphic
to $\Z^2$, with the following property. For every ergodic binary process $\eta$ with nonatomic one-sided
future there exists an $A$-invariant ergodic probability $\mu$ on $X$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
\item The action $(m,n)\mapsto T^m$ on $(\Omega,\eta)$ is a measurable factor.
\item For every finite-index $A_0\le A$ and closed $L\ge A_0$, if $\mu(Lx)>0$, then $\mu(Lx)=1$ and every
lower-rank map (\ref{eq:1}) is constant almost everywhere.
\item $\mu$ is mutually singular with every probability (\ref{eq:2}).
\end{enumerate}
The last two conclusions also hold for every ergodic component of $\mu$ under a finite-index subgroup,
using that subgroup as the acting group.
\end{theorem}

For instance, take independent fair digits. Then $a(1,0)$ has entropy $\log 2$ on the factor in
(i), whereas (ii) precludes recovering even one digit by a lower-rank map induced by a group
homomorphism.

\paragraph{Related constructions.}
Einsiedler and Lindenstrauss \cite[\S3.1]{r4} average a diagonal joining
over a compact group of twists. In Section~\ref{sec:6.3} we show how their example gives a negative
answer to the unrestricted question. The resulting average is almost homogeneous. Wang
\cite[Theorem 1.5 and \S9]{r12} uses a rotating subspace and a section of a Heisenberg nilmanifold to
obstruct an invariant fibration.

In our construction two copies of a representation have opposite commutator forms. On the
diagonal the forms cancel, leaving us free to prescribe the law in the center. At the $3$-adic place
two distinct twists force a supporting subgroup to contain the two copies separately. Their
commutators then give the whole $3$-adic center. A real coordinate with a singular nonatomic
law rules out every average (\ref{eq:2}).

As in Section~\ref{sec:2}, the action is diagonal in a product of split tori and has a compact twist.
It fails the additional class-A condition in Lindenstrauss \cite[Definition 1.4 and Conjecture 4]{r8},
as we check below. The question here is the general one of Einsiedler and Lindenstrauss
\cite[Conjecture 2.4]{r3}. The case of the full positive diagonal group on the space of unimodular real
lattices remains separate.

\paragraph{The two places.}
Every supporting subgroup in (ii) contains a fixed product $D_*$ of two local
groups. A central line survives in the abelianization of its real factor. In the $3$-adic factor the
corresponding line consists of commutators. The lattice identifies a dense subgroup of the real
line with elements of the $3$-adic line in the quotient. This is how the twist, though trivial on
the center, prevents the real line from giving a lower-rank factor.

\paragraph{Consequences.}
Proposition~\ref{result:15} treats finite covers of the arithmetic quotient. In Theorem~\ref{result:16}
we use a division algebra to obtain the compact realization. By coding in blocks of digits,
Proposition~\ref{result:18} realizes a whole finite-entropy mixing system as a factor and transfers the
covariances of a bounded observable to a smooth one. The final corollaries give arbitrarily
slow decay, including at zero entropy, and a simultaneous genericity statement on the mixing
components of one generator.

\subsection{Blocks and the homogeneous fibre}\label{sec:5.1}

Divide the rows and columns into blocks of sizes $1,3,3,1$. Let $F$ be $\R$ or $\Q_3$. For $i=1,2$ let
$x_i\in F^3$ be a column and $y_i\in(F^3)^*$ a row. Write
\[
 U(x_1,y_1,x_2,y_2,z)=
 \begin{pmatrix}
  1&y_1&-y_2&z\\
  0&I_3&0&x_1\\
  0&0&I_3&x_2\\
  0&0&0&1
 \end{pmatrix},
 \qquad D(g_1,g_2,t)=\diag(t,g_1,g_2,t^{-1})
\]
where $z\in F$, $g_i\in\SL_3(F)$ and $t\in F^\times$. Let $N$ consist of the matrices $U$, and put $w(z)=
U(0,0,0,0,z)$, $W=w(F)$ and
\[
 \delta(g)=D(g,g,1),\qquad \tau(t)=D(I_3,I_3,t).
\]
We use the same notation over both fields and over $K$, writing $N(F)$, for example, when we
need to specify the field. In the product of two elements of $N$, the four vector coordinates add
and the central coordinate is
\[
 z+z'+y_1x'_1-y_2x'_2. \tag{7}\label{eq:7}
\]
Conjugation by $D(g_1,g_2,t)$ acts on $N$ by
\[
 x_i\longmapsto tg_ix_i,\qquad
 y_i\longmapsto ty_ig_i^{-1},\qquad
 z\longmapsto t^2z. \tag{8}\label{eq:8}
\]
In (\ref{eq:7}) the two cross terms cancel when $x'_1=x'_2$ and $y_1=y_2$. Hence $V=\{U(x,y,x,y,0)\}$ is an
additive group. Put
\[
 H=V\rtimes\delta(\SL_3),\qquad J_*=N\rtimes\{D(g_1,g_2,1)\}.
\]
It follows from (\ref{eq:7}) and (\ref{eq:8}) that $W$ centralizes $J_*$ and that $WH=W\times H$. For instance, $H(\Oc)$
denotes the subgroup of $H(K)$ whose matrix entries lie in the diagonal copy of $\Oc$.

The space
\[
 Y=H(K)/H(\Oc)
\]
has an invariant probability $m_Y$. To see this, first note that $\Oc$ is discrete and cocompact in $K$.
A fundamental set is $[0,1)\times\Z_3$. Subtract the negative powers in the $3$-adic expansion, then
subtract an integer to put the real coordinate in $[0,1)$. Uniqueness follows from $\Oc\cap\Z_3=\Z$.

For $r\ge 2$, the diagonal copy of $\SL_r(\Oc)$ is discrete in $\SL_r(K)$. Its projection to $\SL_r(\Q_3)$
is dense, since $\Oc$ is dense in $\Q_3$ and the elementary matrices generate $\SL_r(\Q_3)$. As $\SL_r(\Z_3)$
is open, each coset in $\SL_r(K)/\SL_r(\Oc)$ has a representative in $\SL_r(\R)\times\SL_r(\Z_3)$. Two such
representatives differ by right multiplication by an element of $\SL_r(\Z)$. The classical lattice
theorem for $\SL_r(\Z)$ (see, for instance, \cite{r1}) and compactness of $\SL_r(\Z_3)$ give finite volume. For
$r=3$ the projection of $Y$ onto this quotient has compact fibre $(K/\Oc)^6$. The changes of fibre
coordinates preserve Haar probability, giving $m_Y$ after normalization on the base.

\subsection{Two generators}\label{sec:5.2}

Let $C$ be the closure of $4^\Z$ in $\Z_3^\times$. It is an infinite compact group with nonatomic Haar
probability $m_C$. Define $k(u)\in G$ by
\[
 k(u)_\infty=I_8,\qquad k(u)_3=D(I_3,\diag(u,u^{-1},1),1)
 \qquad (u\in C).
\]
Use the same rational diagonal matrix $d(m,n)=\diag(3^m,3^n,3^{-m-n})$ at both places. Set
\[
 a(m,n)=\delta(d(m,n))\,k(4^n)\,\tau(3^m). \tag{9}\label{eq:9}
\]
The real projection determines $m$ and $n$ from the first two entries of either middle block. It is
proper on $\Z^2$, since these entries and their inverses are bounded on compact subsets. Hence $A$
is closed and discrete. At both places it lies in the standard maximal split torus.

A class-A element must in particular fix every limit point of a projective orbit of its powers in
the adjoint representation. For $a(0,1)_3$ the matrix units $E_{24}$ and $E_{57}$ have adjoint eigenvalues
$3$ and $12$, respectively. Their two ratios are $4^{\pm1}$. The point $[E_{24}+E_{57}]$ on their projective line
returns to itself in the limit along powers $3^j$, since $4^{3^j}\to1$ in $\Q_3$. The generator does not fix
it. The same argument applies to every nonzero power of the generator.

\subsection{Coding the center}\label{sec:5.3}

For $\varepsilon\in\Omega$ write
\[
 z_\infty(\varepsilon)=\sum_{j\ge0}\varepsilon_j9^{-j-1},\qquad
 z_3(\varepsilon)=-\sum_{j<0}\varepsilon_j9^{-j-1},\qquad
 z(\varepsilon)=(z_\infty(\varepsilon),z_3(\varepsilon)). \tag{10}\label{eq:10}
\]
The real sum belongs to $[0,1/8]$ and the $3$-adic sum to $\Z_3$. If two codes agree modulo $\Oc$,
their difference is an integer since $\Oc\cap\Z_3=\Z$, and the real bound makes it zero. Each series
determines its digits. Read the real digits from time $0$ forwards and the $3$-adic digits from
time $-1$ backwards. At the first disagreement the difference of the terms exceeds the whole
remaining tail in absolute value, using the $3$-adic absolute value for the second series. Shifting
the indices gives
\[
 9z(\varepsilon)=z(T\varepsilon)+(\varepsilon_0,\varepsilon_0). \tag{11}\label{eq:11}
\]
Both series converge uniformly, so $z$ is continuous. In particular $\mathcal{C}=z_\infty(\Omega)$ is compact. Fixing
the first $r$ real digits covers $\mathcal{C}$ by $2^r$ intervals of length $9^{-r}/8$, so $\mathcal{C}$ is Lebesgue null. Since $z_\infty$
determines the future, $(z_\infty)_*\eta$ is nonatomic.

Consider the continuous map
\[
 \Psi:C\times\Omega\times Y\longrightarrow X,\qquad
 (u,\varepsilon,hH(\Oc))\longmapsto k(u)w(z(\varepsilon))h\Gamma. \tag{12}\label{eq:12}
\]
Right multiplication of $h$ by an element of $H(\Oc)$ does not change the image. We may also add
an element of $\Oc$ to $z(\varepsilon)$, since $w(\Oc)$ commutes with $h$ and is contained in $\Gamma$.

\begin{lemma}\label{result:10}
The map $\Psi$ is a proper embedding. In its coordinates the action is
\[
 (u,\varepsilon,hH(\Oc))\longmapsto
 (4^nu,T^m\varepsilon,\ \delta(d(m,n))\tau(3^m)h\tau(3^m)^{-1}H(\Oc)). \tag{13}\label{eq:13}
\]
\end{lemma}

\begin{proof}
Suppose that two triples have the same image, and write $z=z(\varepsilon)$ and $z'=z(\varepsilon')$. Since
$w$ commutes with $k$ and $H$, we have
\[
 h^{\prime-1}k(u')^{-1}k(u)w(z-z')h\in\Gamma.
\]
The two middle diagonal blocks of this matrix agree at the real place. Each entry belongs to
the diagonal copy of $\Oc$, so the blocks also agree at $3$. Cancelling the middle blocks of $h'$ and $h$
gives $u=u'$. The matrix now belongs to $(WH)(K)\cap\Gamma=w(\Oc)H(\Oc)$. The block coordinates
give this equality and the uniqueness of the two factors. Thus $h^{\prime-1}h\in H(\Oc)$ and $z-z'\in\Oc$,
which gives $\varepsilon=\varepsilon'$ by (\ref{eq:10}).

To prove properness we first consider $hH(\Oc)\mapsto h\Gamma$. The subgroup $H$ is defined over $\Q$ by
the block equalities above and the determinant-one equation on the first middle block. These
equations have degree at most three. Let $\SL_8$ act by right translation on the restrictions to
$\SL_8$ of polynomials in the matrix entries of degree at most three. The subspace of polynomials
vanishing on $H$ has stabilizer $H$. Indeed, if a translation preserves the subspace, evaluating
the translated equations at the identity shows that the translating matrix belongs to $H$.

Let $v$ be a nonzero rational vector spanning the top exterior power of this subspace. In
the corresponding exterior power of the representation, the line through $v$ has stabilizer $H$.
In fact $H$ fixes $v$, since the additive one-parameter groups generating $H$ have no nontrivial
algebraic characters. In rational coordinates the action is given by polynomials with fixed
rational coefficients. Clearing their denominators and those of $v$ puts $\Gamma v$ in a fixed multiple
of the diagonal $\Oc$-lattice in the product of the two local vector spaces. Thus $\Gamma v$ is closed and
discrete.

Suppose $h_i\Gamma$ converges in $X$ with $h_i\in H(K)$. By a local section we can choose $\gamma_i\in\Gamma$ so
that $h_i\gamma_i$ converges in $G$. Then $\gamma_i^{-1}v=(h_i\gamma_i)^{-1}v$ converges and is eventually constant. Fix
$j$ after the sequence has become constant. For $i\ge j$ we have $\gamma_i\gamma_j^{-1}\in H(K)\cap\Gamma=H(\Oc)$, so
the convergent sequence $h_i\gamma_i\gamma_j^{-1}$ represents $h_iH(\Oc)$ in $Y$. For a convergent sequence of images
in (\ref{eq:12}), first pass to a subsequence on which $(u_i,\varepsilon^i)$ converges in the compact space $C\times\Omega$.
Removing the factors $k(u_i)w(z(\varepsilon^i))$ reduces us to the preceding case. This proves properness,
and hence the embedding assertion, since the spaces are metrizable and locally compact.

Finally $\tau(3^m)\in\Gamma$ normalizes $H(\Oc)$. Move it to the right in $a(m,n)k(u)w(z(\varepsilon))h$. By (\ref{eq:8})
the central coordinate is multiplied by $9^m$, which gives the shift in (\ref{eq:13}) by (\ref{eq:11}), first for the
generators and then for all integer powers.
\end{proof}

\subsection{Ergodicity}\label{sec:5.4}

We shall use two elementary facts about $\SL_3(F)$. First, the root groups consisting of the
matrices $e_{ij}(s)=I_3+sE_{ij}$, $s\in F$, $i\ne j$, generate $\SL_3(F)$ by row reduction. Second, in the
standard representation and its dual the differences $gv-v$ generate the whole additive group
of the representation. For the standard representation apply $e_{ij}(s)$ to the $j$th basis vector, and
for the dual multiply the $i$th basis row by its inverse. For a direct sum take $v$ in one summand
at a time.

\begin{lemma}\label{result:11}
Write $R_{m,n}$ for the action on the last coordinate of (\ref{eq:13}). This action on $(Y,m_Y)$
is mixing as $|m|+|n|\to\infty$.
\end{lemma}

\begin{proof}
Each $R_{m,n}$ is the composition of a lattice-preserving automorphism of $H(K)$ with a left
translation, so it preserves $m_Y$. Write $U_Sf=f\circ S^{-1}$ for the unitary operator on $L^2(Y,m_Y)$
associated with a measure-preserving automorphism $S$, and $U_g$ for the operator associated with
left translation by $g\in H(K)$. For $s\in\SL_3(K)$ and $d=d(m,n)$ we have
\[
 U_{R_{m,n}}^{-1}U_{\delta(s)}U_{R_{m,n}}=U_{\delta(d^{-1}sd)}.
\]
Let $f$ have mean zero, and take any weak limit of a subsequence of $U_{R_{m,n}}f$ with $|m|+|n|\to\infty$.
The difference between the largest and smallest of $m,n,-m-n$ tends to infinity since the
three exponents sum to zero. Passing to a further subsequence, let $i,j$ be fixed indices of the
maximum and minimum. Conjugation by $d^{-1}$ contracts the real $e_{ij}$ group and the $3$-adic $e_{ji}$
group. For each $s$ in either group the displayed identity gives
\[
 \|U_{\delta(s)}U_{R_{m,n}}f-U_{R_{m,n}}f\|_2
 =\|U_{\delta(d^{-1}sd)}f-f\|_2\longrightarrow0
\]
by strong continuity. Thus the weak limit is fixed by both root groups in their respective
diagonal copies.

A vector fixed by one root group of $\SL_3(F)$ in a continuous unitary action is fixed by $\SL_3(F)$.
In the corresponding two coordinates let $u$ and $\bar u$ denote the upper and lower elementary shears.
For $t,r\in F^\times$,
\[
 u((t-1)/r)\,\bar u(r)\,u((t^{-1}-1)/r)=
 \begin{pmatrix} t&0\\ r&t^{-1}\end{pmatrix}.
\]
For a vector fixed by $u$, the norm of its displacement by the left side is just the norm of its
displacement by $\bar u(r)$, by unitarity. This tends to zero as $r\to0$, so the vector is fixed by
the limiting diagonal. Choose $|t|_F\ne1$. The three diagonal entries then have distinct absolute
values. Each root group contracts under conjugation by powers of this diagonal in one direction
or the other. The norm of the displacement is unchanged by such conjugation, so every root
group fixes the vector.

The weak limit is therefore fixed by both diagonal $\SL_3$ groups. Conjugation by powers of
$\delta(\diag(3,3,3^{-2}))$ contracts each coordinate line of $V$ at either place in one direction or the
other. The same displacement argument gives invariance under $V(K)$ and hence under $H(K)$.
By transitivity the limit is constant, and by its mean it is zero. Since every bounded sequence
in this Hilbert space has a weakly convergent subsequence, this proves mixing.
\end{proof}

\begin{lemma}\label{result:12}
The pushforward $\mu=\Psi_*(m_C\times\eta\times m_Y)$ is invariant and ergodic under $A$.
\end{lemma}

\begin{proof}
Invariance follows from (\ref{eq:13}). The powers of $4$ are dense in $C$, so multiplication by $4$
is ergodic. Its product with the mixing translation $R_{0,1}$ on $Y$ is ergodic. Thus every $a(0,1)$-invariant
function depends almost everywhere only on $\varepsilon$. If it is also $a(1,0)$-invariant, ergodicity
of $\eta$ makes it constant. By Lemma~\ref{result:10} we recover $\varepsilon$ measurably from the image point, which
gives Theorem~\ref{result:9}(i).
\end{proof}

For later use let $d\ge1$ be an integer and put $A_d=\{a(dm,n):m,n\in\Z\}$. If $\eta$ is invariant and
ergodic under $T^d$ and has nonatomic future, the same proof with $a(d,0)$ gives the conclusion
for $A_d$ with shift $T^{dm}$. The orbit and singularity arguments below still apply. They use only
the product law and nonatomicity, and a finite-index subgroup of $A_d$ has finite index in $A$.

\section{Positive-measure orbits and lower rank}\label{sec:6}

Fix a finite-index subgroup $A_0\le A$. Choose $b\ge1$ such that $a(bm,bn)\in A_0$ for all $m,n\in\Z$.
The two places give different subgroups of a group supporting $\mu$. At the real place we obtain
the diagonal copy of $\SL_3$ in the middle blocks, and at $3$ we obtain the two copies separately.
Put
\[
 D_*=(WH)(\R)\times J_*(\Q_3).
\]
Every point in (\ref{eq:12}) has a representative in $D_*$.

\begin{lemma}\label{result:13}
If $L\le G$ is closed, $A_0\le L$ and $\mu(Lx)>0$ for some $x\in X$, then $D_*\le L$ and
$Lx=L\Gamma/\Gamma$.
\end{lemma}

\begin{proof}
Write $x=g\Gamma$. The orbit $Lx$ is Borel, since $L$ is a countable union of compact sets. By
Fubini, for a set of $(u,\varepsilon)$ of positive $m_C\times\eta$-measure the set of $hH(\Oc)$ mapping to $Lx$ has
positive $m_Y$-measure. Fix such a pair and lift this set to $H(K)$. Since $\Gamma$ is countable, for some
$\gamma\in\Gamma$ the set of $h$ satisfying
\[
 k(u)w(z(\varepsilon))h\in Lg\gamma
\]
has positive Haar measure. By the Steinhaus--Weil theorem the differences $h_1h_2^{-1}$ of elements
of this set contain a neighborhood of the identity. Indeed one can first take a compact subset
of positive finite measure and use continuity of translation of its indicator in $L^2$. The corresponding
differences on the left of the display belong to $L$. Since $w$ centralizes $H$, it follows
that $L$ contains an open subgroup of $k(u)H(K)k(u)^{-1}$.

At the real place we obtain all of $H(\R)$ by connectedness. At the finite place put $c(u)=
\diag(u,u^{-1},1)$. In the middle blocks $L$ contains an open subgroup of the graph
\[
 \{(s,c(u)sc(u)^{-1}):s\in\SL_3(\Q_3)\}.
\]
In fact it contains the whole graph. The element $a(b,0)$ has no twist and acts on both middle
blocks by conjugation by $d(b,0)$. Its three diagonal entries have distinct valuations $b,0,-b$. The
open subgroup contains a ball about the identity in each root group of the graph. Conjugating
these balls by positive and negative powers of $a(b,0)$ gives all the root groups.

Since $m_C$ has no atoms, we can choose two distinct parameters $u,v$ for which $L$ contains the
graph. For the $(1,3)$ root the two graphs contain
\[
 (e_{13}(s),e_{13}(us)),\qquad (e_{13}(s),e_{13}(vs)).
\]
Multiplying the first element by the inverse of the second gives $(I_3,e_{13}((u-v)s))$ for every
$s\in\Q_3$. The graph projects onto the second factor, so we can conjugate this root group by
any determinant-one signed permutation matrix in that factor. This gives all its root groups,
hence the whole second factor. Cancelling the second coordinate in the graph gives the first
factor as well. In particular $k(u)\in L$ for every $u\in C$.

Conjugating the open subgroup above by $k(u)^{-1}$ now gives a neighborhood of the identity
in $V(\Q_3)$. The diagonal copy of $\SL_3(\Q_3)$ expands each coordinate line of $V(\Q_3)$ by a suitable
diagonal element, so $V(\Q_3)\le L$. Take an element of $V$ with only its two equal $x$ coordinates
nonzero. Its commutators with the first $\SL_3$ generate all first-block $x$ translations, by the
elementary differences used in Section~\ref{sec:5}. Taking $y$ alone and repeating the argument for the
second block gives all four vector groups separately. By (\ref{eq:7}) the commutator of a first-block
row translation and a first-block column translation is $w(yx)$. Thus $J_*(\Q_3)\le L$.

All factors of the representative in (\ref{eq:12}) except the purely real element $w(z_\infty(\varepsilon))$ now belong
to $L$, and this element commutes with them. Whenever the image lies in $Lx$ we therefore have
$w(z_\infty(\varepsilon))\in Lg\Gamma$. The law of $z_\infty$ is nonatomic, so uncountably many real central elements occur.
For some fixed $\gamma\in\Gamma$, uncountably many lie in $Lg\gamma$. Their differences generate a nondiscrete
subgroup of the real line. Since $L$ is closed, $W(\R)\le L$. This proves $D_*\le L$. The orbit $Lx$
meets $D_*\Gamma/\Gamma$, so it contains the identity coset and equals $L\Gamma/\Gamma$.
\end{proof}

\begin{lemma}\label{result:14}
For $L$ as in Lemma~\ref{result:13}, every lower-rank map (\ref{eq:1}) is constant on $D_*\Gamma/\Gamma$.
\end{lemma}

\begin{proof}
We may take $\Gamma$ as base point. Indeed, if $\Gamma=l_0x$ with $l_0\in L$, replace $B$ by $\phi(l_0)B\phi(l_0)^{-1}$
and identify the target spaces by right translation. With this choice $B$ contains $\phi(L\cap\Gamma)$.

Choose a sequence $a(m_i,n_i)\in A_0$ with $|m_i|+|n_i|\to\infty$ and $\phi(a(m_i,n_i))\to1$. If the
restriction of $\phi$ to $A_0$ has a nontrivial kernel, take powers of a nonidentity element of the kernel.
Otherwise $\phi(A_0)$ is isomorphic to $\Z^2$ and cannot be discrete by the lower-rank hypothesis. We
can then take distinct elements whose images tend to the identity.

The three exponents $m_i,n_i,-m_i-n_i$ sum to zero, so the difference between the maximum
and minimum tends to infinity. Pass to a subsequence on which the indices of both are fixed.
In the real diagonal copy of $\SL_3$, conjugation by $a(m_i,n_i)$ contracts the root group with row
at the minimum and column at the maximum. In each of the two $3$-adic copies it contracts
the opposite root group, since $|3|_3=1/3$ and the twist has unit entries. For each contracted
element $v$, continuity gives
\[
 \phi(v)=\lim_i\phi(a(m_i,n_i))\phi(v)\phi(a(m_i,n_i))^{-1}=1.
\]
By normality of the kernel we can conjugate by signed permutation matrices to obtain every
root group in the three copies. Commutators with the vector groups put $V(\R)$ and the four
$3$-adic vector groups in the kernel. The commutators of the latter give $W(\Q_3)$. Hence
\[
 H(\R)\times J_*(\Q_3)\ \le\ \ker\phi.
\]

It remains to consider $W(\R)$. For $r\in\Oc$ the diagonal element $(w(r),w(r))$ belongs to $D_*\cap\Gamma$.
Its image lies in $B$ and equals $\phi((w(r),1))$. Since $\Oc$ is dense in $\R$ and $B$ is closed, $\phi(W(\R))\subset B$.
Thus $\phi(D_*)\subset B$, as required.
\end{proof}

The two lemmas prove Theorem~\ref{result:9}(ii), since $\mu$ gives full measure to $D_*\Gamma/\Gamma$. Although only
the exponent $m$ acts on the digit sequence, no lower-rank map (\ref{eq:1}) can recover that sequence.

\subsection{Singularity and components}\label{sec:6.1}

Take $p(g_\infty)=(g_\infty)_{1,8}$ and let $X_E$ be as in Lemma~\ref{result:1}. In the representatives (\ref{eq:12}) the upper
right entry at the real place is exactly $z_\infty(\varepsilon)$ by (\ref{eq:7}). The law of this entry is nonatomic and
supported on the null set $\mathcal{C}$. In particular,
\[
 \mu(X_{\mathcal{C}\setminus D})=1\quad\text{for every countable }D\subset\R. \tag{14}\label{eq:14}
\]
Lemma~\ref{result:1} gives mutual singularity with every almost homogeneous probability and every countable
mixture of such probabilities.

As in Section~\ref{sec:2}, the ergodic components under a finite-index subgroup are absolutely continuous
with respect to $\mu$. Hence (\ref{eq:14}) holds on each component, and every orbit of positive
component measure has positive $\mu$-measure. Since a further finite-index subgroup still has
finite index in $A$, Lemmas~13 and~14 apply on each component as well. This completes the
proof of Theorem~\ref{result:9}.

\subsection{Finite covers}\label{sec:6.2}

\begin{proposition}\label{result:15}
Let $\Gamma'\le\Gamma$ have finite index $k$. On $X'=G/\Gamma'$ let $\mu'$ be a probability whose
projection to $X$ is absolutely continuous with respect to $\mu$. Then $\mu'$ is mutually singular with
every almost homogeneous probability on $X'$. On any orbit of positive $\mu'$-measure of a closed
group $L\ge A_0$ as in Lemma~\ref{result:13}, every lower-rank map has at most $k$ essential values. If $\mu'$
is $A_0$-invariant, then after a further finite-index restriction these maps are constant on almost
every ergodic component giving the orbit positive mass.
\end{proposition}

\begin{proof}
Let $\pi:X'\to X$ be the projection. By (\ref{eq:14}), $\mu'(\pi^{-1}X_{\mathcal{C}\setminus D})=1$ for every countable
$D$. For an almost homogeneous probability on $X'$ the chart argument of Lemma~\ref{result:1} gives a
countable $D$ for which this set has measure zero. In that argument we test all $\gamma\in\Gamma$, since we
are taking the inverse image of a set defined on $X$.

The inverse image of $D_*\Gamma/\Gamma$ has full $\mu'$-measure and is the union of at most $k$ orbits $D_*\gamma\Gamma'/\Gamma'$
with $\gamma\in\Gamma$. An $L$-orbit of positive $\mu'$-measure projects to an orbit of positive $\mu$-measure, so
$D_*\le L$ by Lemma~\ref{result:13}. It follows that the $L$-orbit contains every one of these $D_*$-orbits that it
meets.

On each such orbit take $\gamma\Gamma'$ as base point. The kernel calculation in Lemma~\ref{result:14} is unchanged.
For the last step consider the permutation action of $\Gamma$ on the $k$ cosets in $\Gamma/\Gamma'$. Its kernel
contains every $k!$th power, so the stabilizer of $\gamma\Gamma'$ in $L$ contains the diagonal elements $w(r)$ for
all $r\in k!\Oc$. These $r$ are still dense in $\R$. Thus the map is constant on each of the indicated
$D_*$-orbits, proving the bound of $k$.

Finally $a(m,n)\in D_*\tau(3^m)$ and $\tau(3)$ normalizes $D_*$. Restrict to the elements $a(m,n)\in A_0$
with $k!\mid m$. Then $\tau(3^m)$ belongs to the permutation kernel, so every indicated orbit is invariant.
Almost every ergodic component gives full measure to their union and hence to one of them.
This proves the last assertion.
\end{proof}

\subsection{What the compact twist alone gives}\label{sec:6.3}

We adapt the construction of Einsiedler and Lindenstrauss \cite[\S3.1]{r4} to two copies of $G_1/\Gamma_1$,
where $G_1=\SL_3(K)$ and $\Gamma_1=\SL_3(\Oc)$. For $u\in C$ put $c_u=(I_3,\diag(u,u^{-1},1))\in G_1$. Let $\Z^2$
act by
\[
 (d(m,n),c_{4^n}d(m,n)).
\]
Choose $h\Gamma_1$ and $u$ independently with their Haar probabilities, and take the law of $(h\Gamma_1,c_uh\Gamma_1)$.
This is the average of the diagonal joining over the compact group of twists in the second
coordinate. In \cite[\S3.1]{r4} the lattice is assumed torsion-free for simplicity. Here the compact
group of twists meets every conjugate of $\Gamma_1$ trivially. Indeed, the real component of a twist
is the identity, and a lattice element with this real component is itself the identity. This also
proves uniqueness of the parameter $u$. The product argument of Lemmas~11 and~12, with the
vector groups omitted, gives ergodicity.

The graph argument of Lemma~\ref{result:13} shows that any closed supporting subgroup containing
the acting group contains the real diagonal copy and both separate $3$-adic copies of $\SL_3$. The
kernel argument of Lemma~\ref{result:14} puts all three in the kernel of any lower-rank homomorphism in
(\ref{eq:1}). Thus the corresponding factor measure is a point mass.

To see that the measure cannot be homogeneous, suppose it were. Its stabilizer would be
a closed group containing the acting group and having an orbit of full measure. In particular
it would contain every elementary shear in the second $3$-adic copy. But a nonidentity shear in
that copy takes the parametrized set off itself. Indeed, equality in the first quotient identifies
the two $h$'s up to right multiplication by a lattice element. Comparing the real coordinates in
the second quotient forces the same lattice element there. The shear would then be a quotient
of two diagonal matrices.

Thus the compact average already gives a negative answer to the unrestricted question once
one considers its supporting subgroups. It is itself of the form (\ref{eq:2}). In Theorem~\ref{result:9} the central
coordinate carries the prescribed process, and its singular law rules out every such average.

\section{Compact support and a fixed observable}\label{sec:7}
The space $Y$ in Section~\ref{sec:5} has finite volume but is noncompact. We replace its middle $\SL_3$ by the group of a division algebra. At both places this gives the same local group as before, now acting on three columns, and the arithmetic quotient is compact. Put
\[
  \widehat G=\SL_{20}(K),\qquad \widehat\Gamma=\SL_{20}(\Oc),\qquad
  \widehat X=\widehat G/\widehat\Gamma.
\]
As before, smoothness means smoothness in the real variables and local constancy in the $3$-adic variables in product charts.

\begin{theorem}\label{result:16}
All conclusions of Theorem~\ref{result:9} hold on $\widehat X$ for a fixed discrete group in a product of maximal split tori and measures supported in a common compact invariant set $\mathcal K$. The digit $\varepsilon_0$ on $\mathcal K$ is the restriction of one smooth compactly supported function. The set $\mathcal K$ lies in a compact homogeneous subspace on which the three conclusions of Theorem~\ref{result:9} hold for the action of the same $A$ in the smaller ambient group.
\end{theorem}

\subsection{An explicit division algebra}\label{sec:7.1}
Let $\zeta_7$ be a primitive seventh root of unity and put $\theta=\zeta_7+\zeta_7^{-1}$. The field $E=\Q(\theta)$ is cyclic of degree three. Its Galois group is generated by $\sigma$ with $\sigma(\theta)=\theta^2-2$, and the minimal polynomial of $\theta$ is
\[
 P(X)=X^3+X^2-2X-1.
\]
The polynomial has no root modulo either $2$ or $3$. Thus it is irreducible modulo both primes and the local extensions are unramified cubic fields. Form the cyclic algebra
\[
 \mathcal B=E\oplus Ej\oplus Ej^2,\qquad j^3=2,\qquad jx=\sigma(x)j\quad(x\in E).
\]
To see that $\mathcal B$ is a division algebra, use the unramified valuation at $2$, with $v_2(2)=1$ and $v_2(0)=+\infty$. Assign to a nonzero $\sum_{i=0}^2 x_i j^i$ the minimum of $v_2(x_i)+i/3$. The finite values have distinct fractional parts, so the minimum occurs just once. Since $\sigma$ preserves the valuation and $j^3=2$, the product of the two terms of least value is the unique term of least value in the product. It cannot cancel. Thus $\mathcal B$ has no zero divisors, and finite dimensionality gives inverses for all nonzero elements.

For $F=\R$ or $\Q_3$ put $E_F=E\otimes_{\Q}F$ and $\mathcal B_F=\mathcal B\otimes_{\Q}F$. We show that $\mathcal B_F\simeq M_3(F)$. First choose $b\in E_F^\times$ of norm $2$. Over $\R$ we can do this since $E_{\R}=\R^3$. At $3$ use
\[
 \operatorname{Norm}_{E/\Q}(-1+t\theta)=-1-t+2t^2+t^3
\]
and apply Hensel's lemma to the equation with right side $2$. Modulo $3$ the root $t=0$ is simple. Now let $E_F$ act on itself by multiplication, with $j$ acting by $b\sigma$. The norm condition gives $(b\sigma)^3=2$ and the commutation relation follows from the definition. After extending scalars to a splitting field of $E_F$, the three diagonal idempotents and the weighted cyclic permutation give all the matrix units. Hence the representation identifies $\mathcal B_F$ with $M_3(F)$ already over $F$.

Use the order $\mathcal D=\sum_{i=0}^2\Z[\theta]j^i$ with basis $\theta^a j^i$, $0\le a,i\le2$. For $x\in\mathcal B_F$ let $\lambda_x$ be the 9-by-9 matrix of left multiplication in this basis. Put
\[
 S(F)=\{\lambda_x:\det\lambda_x=1\}.
\]
This is the centralizer in $\SL_9(F)$ of the nine right multiplication matrices of the basis elements. Indeed an operator commuting with right multiplication is left multiplication by the image of $1$. Under the local splitting, left multiplication acts on each of the three columns by the same 3-by-3 matrix. Its determinant on the algebra is the cube of the determinant of that matrix. Neither local field contains a nontrivial cube root of unity, since $-3$ is a square in neither field. Thus $S(F)$ identifies with $\SL_3(F)$. We write $S(K)=S(\R)\times S(\Q_3)$.

\begin{lemma}\label{result:17}
Writing $S(\Oc)=S(K)\cap\SL_9(\Oc)$, the quotient $S(K)/S(\Oc)$ is compact.
\end{lemma}
\begin{proof}
Let $(s_i)$ be a sequence in $S(K)$. By the density used in Section~\ref{sec:5} we can choose $\gamma_i\in\SL_9(\Oc)$ with $(s_i\gamma_i)_3\in\SL_9(\Z_3)$. Fix $i$ and identify each nonzero $v\in\Z^9$ with its element of $\mathcal D$. Then $y=\gamma_i v$ belongs to $\mathcal D[1/3]$, so $\det\lambda_y\in\Oc$. This determinant is nonzero since $\mathcal B$ is a division algebra. It is also $3$-integral, since
\[
 \det\lambda_{s_{i,3}y}=\det\lambda_y,\qquad s_{i,3}y\in\mathcal D\otimes\Z_3.
\]
Thus $\det\lambda_y$ is a nonzero integer. At the real place we likewise have $\det\lambda_{s_{i,\infty}y}=\det\lambda_y$, of absolute value at least one. The polynomial $x\mapsto\det\lambda_x$ vanishes at zero. By continuity, some fixed neighborhood of zero contains no nonzero vector of any lattice $(s_i\gamma_i)_\infty\Z^9$.

By Mahler's compactness criterion~\cite{r9} we can pass to a subsequence and multiply each $\gamma_i$ on the right by an element of $\SL_9(\Z)$ to obtain convergence at the real place. This leaves $(s_i\gamma_i)_3$ in the compact group $\SL_9(\Z_3)$, so after a further subsequence $s_i\gamma_i$ converges at both places. For each of the nine right multiplication matrices $M$,
\[
 (s_i\gamma_i)^{-1}M(s_i\gamma_i)=\gamma_i^{-1}M\gamma_i
\]
converges and has entries in $\Oc$. By discreteness it is eventually constant. Choose $j$ so that all nine matrices are constant for $i\ge j$. Then $\gamma_i\gamma_j^{-1}$ centralizes all nine and belongs to $S(\Oc)$. The representatives $s_i\gamma_i\gamma_j^{-1}$ converge, proving the lemma.
\end{proof}

\subsection{The compact model}\label{sec:7.2}
\begin{proof}[Proof of Theorem~\ref{result:16}]
Use blocks of sizes $1,9,9,1$, with the basis of $\mathcal D$ in each middle block. Replace each middle $\SL_3$ in Section~\ref{sec:5} by $S$ and the three-dimensional vector spaces by nine-dimensional ones. Denote the resulting groups by $\widehat N,\widehat V,\widehat H,\widehat J_*$, retaining the notation $w,\delta,\tau$ for the corresponding matrices. Put
\[
 G_c=\widehat J_*(K)\rtimes\tau(3^\Z),\qquad \Gamma_c=G_c\cap\widehat\Gamma.
\]
The group $G_c$ is closed. Indeed, the upper left entry belongs to the closed discrete subgroup $3^\Z$ of $K^\times$ and stays invertible in any invertible block triangular limit. In a convergent sequence this entry is therefore eventually constant, and $\widehat J_*(K)$ is closed.

The quotient of $\widehat J_*(K)$ by its integral points projects to the product of two copies of $S(K)/S(\Oc)$, compact by Lemma~\ref{result:17}. In the fibre, first reduce each vector coordinate modulo $\Oc$, then reduce the central coordinate. The order matters because of (\ref{eq:7}). This gives a relatively compact set of representatives. The base stabilizers are discrete, so the projection has local sections and the quotient is compact. The same argument with one copy of the base gives compactness of $\widehat Y=\widehat H(K)/\widehat H(\Oc)$.

The determinant-one actions preserve Haar measure on the vector and nilpotent groups, giving invariant probabilities on these compact quotients. Also $\tau(3^\Z)\subset\widehat\Gamma$ normalizes the integral points and preserves Haar measure by $|3|_\infty |3|_3=1$. Thus $G_c/\Gamma_c$ is compact, has invariant probability and embeds as a closed orbit in $\widehat X$.

In each local splitting let $d(m,n)$ and $c(u)$ act as before, on each of the three columns. Formula~(\ref{eq:9}) gives a subgroup of $G_c$, diagonal in suitable local bases. Its real projection is still proper. We keep the original basis of $\mathcal D$ for the arithmetic lattice.

To check injectivity of (\ref{eq:12}) with $\widehat Y$ in place of $Y$, argue as in Lemma~\ref{result:10}. The two middle blocks of the lattice element agree at the real place, hence at both places, so the twists agree. The intersection of each middle group with the integral matrices is $S(\Oc)$. The column entries give integral column coordinates directly. Multiplying the two rows by the inverse middle block gives integral row coordinates, equal up to sign. This gives the same integral intersection as before, with the center unchanged. Compactness of the domain now gives an embedding. Let $\mathcal K$ be its image.

The action in these coordinates is still (\ref{eq:13}). The root group arguments of Sections~5 and~6 take place in the local $\SL_3$ groups. Each new vector module is a sum of three standard or three dual modules, so the contractions and elementary differences apply one summand at a time. This gives mixing on $\widehat Y$ and ergodicity of the product action as in Lemmas~11 and~12. Two twists still separate the same root in $\SL_3$. A row and a column in dimension nine give any element of the center as a commutator, and the lattice in the center is unchanged. Hence the orbit and lower-rank conclusions hold even for supporting groups in $\widehat G$.

For singularity apply Lemma~\ref{result:1} to the upper right entry $(1,20)$, using the compact open subgroup $\SL_{20}(\Z_3)$ at the finite place. The lemma also applies to the quotient by $\Gamma_c$ in $G_c$, since every closed subgroup of $G_c$ is closed in $\widehat G$.

Finally the two subsets of $\mathcal K$ given by $\varepsilon_0=0$ and $\varepsilon_0=1$ are disjoint and compact. Cover the second by finitely many product neighborhoods disjoint from the first. In each chart take a real bump function times the indicator of a compact open set in the finite coordinate, with the products equal to one on smaller neighborhoods still covering the second set. If the resulting functions are $f_i$, then $1-\prod_i(1-f_i)$ is smooth and compactly supported and agrees with $\varepsilon_0$ on $\mathcal K$.
\end{proof}

\section{Slow correlations of a smooth observable}\label{sec:8}

We use the compact model of Theorem~\ref{result:16}. Write $\Psi,Y,a$ for the corresponding map, quotient
and group elements, and recall that $A_d=\{a(dm,n):m,n\in\Z\}$. Fix a smooth compactly
supported $F$ on $\widehat X$ equal to $\varepsilon_0$ on $\mathcal K$.

\subsection{Finite generators and smooth observables}\label{sec:8.1}

\begin{proposition}\label{result:18}
Let $(Z,\sigma,\lambda)$ be an invertible mixing system on a standard probability space,
and let $f$ be bounded and real. Choose $c>0$ with $c\|f\|_\infty\le 1/4$. For some $d\ge1$ there is a
measure as in Theorem~\ref{result:16} for $A_d$ such that, for every $m\ne0$ and every $n\in\Z$,
\[
  \operatorname{Cov}_\mu(F\circ a(dm,n),F)=c^2\operatorname{Cov}_\lambda(f\circ\sigma^m,f).
  \tag{15}\label{eq:15}
\]
In fact, for every $j\ge2$, distinct integers $m_1,\ldots,m_j$ and arbitrary integers $n_i$, put $\bar F=\int F\,d\mu$
and $\bar f=\int f\,d\lambda$. Then
\[
  \int\prod_{i=1}^{j}\big(F\circ a(dm_i,n_i)-\bar F\big)\,d\mu
  = c^j\int\prod_{i=1}^{j}\big(f\circ\sigma^{m_i}-\bar f\big)\,d\lambda.
  \tag{16}\label{eq:16}
\]
One may take $d=1$ for the moment formulas alone. If the source has finite entropy, one may
in addition arrange that $(m,n)\mapsto\sigma^m$ on the entire source is a measurable factor.

The ergodic components of $a(d,0)$ are mixing. On each of them the same formulas hold with
all transverse parameters zero. The same conclusions are available in $X_6$ of Theorem~\ref{result:2}.
\end{proposition}

\begin{proof}
To recover a source of finite entropy as a factor, take a finite generating partition. For
a nonatomic source this exists by Krieger's theorem \cite{r7}. A mixing system with an atom is a
single point modulo null sets. Choose $d$ so the partition symbols fit in $d-1$ bits. For the
correlation formula alone take $d=1$ and omit the symbols.

Given $z\in Z$, put the symbol of $\sigma^jz$ in the last $d-1$ digits of block $j$, at indices $dj+
1,\ldots,dj+d-1$. For the first digit of each block take independent uniform variables $U_j$ on
$[0,1]$, independent of $z$, and set
\[
  \varepsilon_{dj}=\mathbf 1_{\{U_j\le1/2+cf(\sigma^jz)\}},\qquad
  \mathbb P(\varepsilon_{dj}=1\mid z)=1/2+cf(\sigma^jz).
\]
Together with the symbols, these digits form a factor of the product of the original system with
an independent Bernoulli shift. The resulting law is therefore mixing under $T^d$. Reading the
symbols recovers the source modulo null sets when a generator was used. Conditionally on $z$,
each sampled digit has either value with probability at most $3/4$. Thus any prescribed word
of $r$ consecutive blocks has probability at most $(3/4)^r$, proving nonatomicity of both half-laws.
For $m\ne0$,
\[
  \operatorname{Cov}(\varepsilon_{dm},\varepsilon_0)=c^2\operatorname{Cov}_\lambda(f\circ\sigma^m,f).
\]

Use this law for the measure $\mu$ in the compact construction. Fixing $u\in C$ gives a probability
$\mu_u$ for which $a(d,0)$ is the product of $T^d$ and $R_{d,0}$, both mixing. Thus $\mu=\int\mu_u\,dm_C(u)$ is its
ergodic decomposition.

In all of these measures $F\circ a(dm,n)$ reads exactly $\varepsilon_{dm}$ on $\mathcal K$. At distinct block indices the
digits are conditionally independent given $z$, with centered conditional expectations $c(f(\sigma^{m_i}z)-
\bar f)$. Multiplication and integration give (\ref{eq:16}) and hence (\ref{eq:15}), independently of $u$. Distinctness
matters, since the sampling adds conditional variance at a repeated time.

For $X_6$ take the auxiliary processes of Section~\ref{sec:2.6} and the same first sequence. We restrict
the action to $a(dm,n)$. Ergodicity only requires ergodicity of $T^d$ on the first sequence. The
future and past are nonatomic by the independent sampling bound on either side. At fixed $u$
the product of $T^d$ on the first sequence and nonzero powers of the auxiliary mixing shifts is
mixing. The orbit and singularity proofs, and the digit computation for the fixed function of
Theorem~\ref{result:2}, apply unchanged.
\end{proof}

\subsection{A flow as a source and a direct construction}\label{sec:8.2}

Here is a conditional application of Proposition~\ref{result:18}. Suppose a smooth Anosov flow on a compact
manifold has a mixing physical measure $\lambda$. Write $\sigma$ for its time-one map. For a prescribed
positive sequence $h(m)\to0$, suppose a bounded real observable $f$ satisfies
\[
  \limsup_{m\to\infty}
  \frac{|\operatorname{Cov}_\lambda(f\circ\sigma^m,f)|}{h(m)}=+\infty.
\]
The entropy is finite since $\sigma$ is Lipschitz on a compact manifold of finite dimension. Thus we
can retain the whole time-one system as a factor for $A_d$. By (\ref{eq:15}) we obtain
\[
  \limsup_{m\to\infty}\inf_{n\in\Z}
  \frac{|\operatorname{Cov}_\mu(F\circ a(dm,n),F)|}{h(m)}=+\infty.
  \tag{17}\label{eq:17}
\]
The absolute correlations tend to zero uniformly in $n$ since the right hand side of (\ref{eq:15}) is independent
of $n$ and $\sigma$ is mixing. The following construction gives slow decay for any prescribed
rate without assuming the existence of such a flow.

\begin{corollary}\label{result:19}
For every $h:\N_{\ge1}\to(0,\infty)$ tending to zero, one can choose $\mu$ for the fixed
observable $F$, with $d=1$, so that for $a=a(1,0)$,
\[
  \operatorname{Cov}_\mu(F\circ a^n,F)\longrightarrow0,\qquad
  \frac{\operatorname{Cov}_\mu(F\circ a^n,F)}{h(n)}\longrightarrow+\infty.
\]
\end{corollary}

\begin{proof}
Let $s_j=2^{-j-2}$ for $j\ge1$. Choose increasing positive integers $N_j$ tending to infinity so
that $h(n)\le s_j^2/j$ for $n\ge N_j$. For each $j$ take an independent stationary symmetric two-state
chain $(X_{j,n})_{n\in\Z}$ on $\{-1,1\}$ with one-step correlation $r_j=1-1/(2N_{j+1})$, using probability
$(1+r_j)/2$ of staying put. Their joint shift is mixing by approximation by finite cylinders. For
$f=\sum_{j\ge1}s_jX_{j,0}$ the covariance at time $n$ is $\sum_j s_j^2r_j^n$ by independence and the Markov property.
It tends to zero by dominated convergence. For $N_j\le n<N_{j+1}$ it is at least $s_j^2/2$ by Bernoulli's
inequality. Since $\sum_j s_j=1/4$, we can apply Proposition~\ref{result:18} with $c=d=1$. On the indicated
interval the quotient by $h(n)$ is at least $j/2$, which proves the assertion.
\end{proof}

The assertion concerns the observable $F$. The whole action has a compact rotation as a
factor and hence cannot be mixing.

\subsection{Slow decay at zero entropy}\label{sec:8.3}

The independent sampling in Proposition~\ref{result:18} is useful for exact transfer. For slow decay one
can dispense with that sampling and keep the entropy zero.

\begin{corollary}\label{result:20}
For any positive sequence $h(m)\to0$ there is a measure as in Theorem~\ref{result:2} on $X_6$
with zero entropy for every element, for which $a(1,0)$ is mixing on every fixed-$u$ component.
With the same fixed smooth digit function $F$ of that theorem,
\[
  c_m=\operatorname{Cov}_{\mu_u}(F\circ a(m,0),F)=\operatorname{Cov}_\mu(F\circ a(m,n),F)
  \ \longrightarrow0,\qquad c_m/h(m)\longrightarrow+\infty.
\]
These equalities hold for all $u$ and $n$. The correlations are nonnegative.
\end{corollary}

\begin{proof}
The Markov chains used above contribute entropy. To avoid this we vary the speed of
a zero-entropy flow instead. Use the compact horocycle flow $H_t$ and Haar probability from
Section~\ref{sec:2.6}. On one copy choose a measurable partition with masses $p_j=2^{-j}$ for $j\ge1$. Let
$J_m$ denote its label at time $m$. By mixing choose strictly increasing integers $N_j$ such that for
every $m\ge N_j$,
\[
  \mathbb P(J_0=J_m=j)\ge p_j^2/2,\qquad
  h(m)\le p_j^2/(32j).
\]
Choose a measurable fair sign $b$ on the flow space, meaning that its values $1,-1$ have equal
probability. Its autocorrelation $\rho(t)=\int b\,(b\circ H_t)$ is continuous at zero by strong continuity and
equals one there. For each $j$ choose $\tau_j>0$ with $\rho(t)\ge1/2$ on $[0,\tau_jN_{j+1}]$. Take independent
Haar points $x_j,y_j$ on two new copies per $j$, independent also of the labels. Define a stationary
binary process by
\[
  Z_{j,m}=b(H_{\tau_jm}x_j)b(H_{\tau_jm}y_j),\qquad
  \varepsilon_m=(1+Z_{J_m,m})/2.
\]
The product of the time-one label system and all the time-$\tau_j$ systems is mixing and has zero
entropy. Mixing follows first for finite cylinders and then by approximation. For entropy,
the increasing finite products generate the full sigma algebra and each has zero entropy by
the estimate of Section~\ref{sec:2.6} with the time step rescaled. Equivalently, approximate any finite
partition in conditional entropy by one depending on a finite product. The binary law is a
nonconstant mixing factor and has nonatomic halves.

The label process is independent of the array $(Z_{j,m})_{j,m}$. If $J_0\ne J_m$, the two selected
signs are independent and centered. If $J_0=J_m=j$, independence of the two copies gives
$\mathbb E(Z_{j,m}Z_{j,0})=\rho(\tau_jm)^2$. This square prevents cancellation. Thus
\[
  \operatorname{Cov}(\varepsilon_m,\varepsilon_0)
  =\tfrac14\sum_{j\ge1}\mathbb P(J_0=J_m=j)\rho(\tau_jm)^2.
\]
For $N_j\le m<N_{j+1}$ the $j$th summand including the prefactor is at least $p_j^2/32$. The ratio
to $h(m)$ is at least $j$, and the covariance tends to zero by mixing. Use this law on the first
sequence and the mixing auxiliary laws of Section~\ref{sec:2.6}. Equation (\ref{eq:3}) and the entropy identity
give all conclusions.
\end{proof}

\subsection{Genericity on the mixing components}\label{sec:8.4}

The slow decay on the components can hold simultaneously for a residual set of test functions.
Use either the central model $\widehat X$ with the Markov source, or with a flow satisfying the preceding
hypothesis, or $X_6$ with the zero-entropy law of Corollary~\ref{result:20}. In the latter case set $d=1$. Fix a
compact set $K_0$ in the chosen space containing the support of $F$ and a compact open subgroup
$U_0$ of the finite-place group fixing $F$. Such a subgroup exists by local constancy and compact
support. Let $\mathcal E$ be the real Fr\'echet space of $U_0$-invariant smooth functions supported in $K_0$,
with the seminorms of uniform convergence of the real derivatives of every order. Equivalently,
on finitely many relatively compact product charts covering $K_0$, the finite coordinate separates
into finitely many open pieces by $U_0$-invariance. Limits of smooth functions in these seminorms
are smooth on the real charts and retain the support and invariance conditions.

\begin{corollary}\label{result:21}
For a residual set of $H\in\mathcal E$, setting $a=a(d,0)$, we have
\[
  \sup_{u\in C}|\operatorname{Cov}_{\mu_u}(H\circ a^m,H)|\longrightarrow0,\qquad
  \limsup_{m\to\infty}\min_{u\in C}\frac{|\operatorname{Cov}_{\mu_u}(H\circ a^m,H)|}{h(m)}=+\infty.
\]
\end{corollary}

\begin{proof}
For these observables only finitely many $u$ need be considered, say $u_1,\ldots,u_r$. Indeed
$\mu_u=k(u)_*\mu_1$, $k(u)$ commutes with $a$, and the preimage of $U_0$ in $C$ is open with finite index.
Mixing on each component gives the first assertion.

Let $Q_{m,i}(H)$ denote the covariance on the $i$th component divided by $h(m)$. For any positive
integers $B,N$, the set on which $\min_i|Q_{m,i}(H)|>B$ for some $m>N$ is open by continuity.
To see density, choose $2r+1$ distinct numbers $t$ so small that $H+tF$ stays in any prescribed
neighborhood of $H$. For every $i$ the function $Q_{m,i}(H+tF)$ is quadratic in $t$, with the same
leading coefficient $Q_{m,i}(F)$ for all $i$. By the choice of $F$, there is a subsequence along which
the absolute value of this coefficient tends to infinity. Bounded values of a quadratic at any
three of the chosen points bound its leading coefficient by interpolation, uniformly since there
are finitely many triples. For some $m>N$ each $i$ therefore excludes at most two points by
the inequality $|Q_{m,i}(H+tF)|\le B$. One point remains. Intersect the open dense sets over
$B,N$.
\end{proof}

\paragraph{Formal proof.}
The Lean formalization covers Theorem~\ref{result:2}, Lemma~\ref{result:3} and the decomposition
into minimal uniquely ergodic pieces under finite-index restriction in Section~\ref{sec:2.5}. It proves
singularity directly for the measures of Theorem~\ref{result:2}. It also proves the recurrence argument in
Proposition~\ref{result:7} for a general target space. The general Lemma~\ref{result:1}, the finite-cover and mixing arguments in Section~\ref{sec:2}, the applications to projective spaces and Grassmannians in Proposition~\ref{result:7},
and the other results of Sections 3--8 are outside the formal proof.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed with
the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra.
The author is responsible for the content.

\end{document}